\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[inner=29.5mm,outer=29.5mm,top=27mm,bottom=26mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{booktabs,enumitem,needspace,fancyhdr,titlesec,xcolor}
\definecolor{link}{RGB}{19,54,94}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,
  bookmarksdepth=3,colorlinks,linkcolor=link,citecolor=link,
  urlcolor=link,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Serre modularity over real quadratic fields},
  pdfauthor={Lassina Demb\'el\'e, Luis V. Dieulefait, Nuno Freitas and Ariel Pacetti},
  pdfsubject={Hilbert modular forms and four-dimensional Galois representations},
  pdfkeywords={Serre modularity, compatible systems, automorphy lifting, crystalline deformation rings}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\textup{(\arabic*)}}
\newif\ifappendices
\newcommand{\sectionnumber}{\ifappendices Appendix~\fi\thesection.}
\titleformat{\section}[block]{\centering\large\bfseries}{\sectionnumber}{.6em}{}
\titleformat{\subsection}[block]{\normalsize\bfseries}{\thesubsection.}{.45em}{}
\titleformat{\subsubsection}[runin]{\normalsize\bfseries}{\thesubsubsection.}{.45em}{}[.]
\titleformat{\paragraph}[runin]{\normalsize\itshape}{}{0pt}{}
\titlespacing*{\section}{0pt}{18pt plus 3pt minus 3pt}{9pt}
\titlespacing*{\subsection}{0pt}{13pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{10pt plus 2pt minus 2pt}{.55em}
\titlespacing*{\paragraph}{0pt}{8pt plus 2pt minus 2pt}{.5em}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{2em}{2.6em}}
\newcommand{\contents}{%
  \begingroup\small\setlength{\parskip}{0pt}
  \begin{center}\normalsize\scshape Contents\end{center}%
  \vspace{-3pt}\@starttoc{toc}%
  \endgroup}
\makeatother

\newcommand{\bF}{\overline{\F}}
\newcommand{\bQ}{\overline{\Q}}
\newcommand{\br}{\overline r}
\newcommand{\bV}{\overline V}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbf F}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\TT}{\mathcal T}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\begin{document}
\thispagestyle{plain}

\pdfbookmark[0]{Serre modularity over real quadratic fields}{title}
\begin{center}
{\Large\bfseries Serre modularity over real quadratic fields}\\[8pt]
{\large Lassina Demb\'el\'e$^{1}$,\quad Luis V. Dieulefait$^{2}$,\quad Nuno Freitas$^{3}$,\quad Ariel Pacetti$^{4}$}\\[6pt]
{\small
$^{1}$Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom\\[1pt]
$^{2}$Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, 08007 Barcelona, Spain\\
\hspace*{1em}and Centre de Recerca Matem\`atica (CRM), 08193 Bellaterra, Spain\\[1pt]
$^{3}$Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain\\[1pt]
$^{4}$CIDMA, Departamento de Matem\'atica, Universidade de Aveiro, 3810-193 Aveiro, Portugal\\[3pt]
\texttt{lassina.dembele@kcl.ac.uk}\quad \texttt{ldieulefait@ub.edu}\\[1pt]
\texttt{nuno.freitas@icmat.es}\quad \texttt{apacetti@ua.pt}
}\\[5pt]
{\small 19 December 2026}
\end{center}

\begin{abstract}
We prove Serre's modularity conjecture
over all real quadratic fields.
\end{abstract}
\smallskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 11F80; Secondary 11F33, 11F41, 11R39, 11S25.\par
\noindent\textbf{Keywords.} Serre's conjecture; Hilbert modular forms; compatible systems; crystalline deformation rings; automorphy lifting.\par}

\medskip
\contents
\clearpage

\section{Introduction}\label{intro}
For a number field $K$ write $G_K=\Gal(\bQ/K)$. A
two-dimensional representation of $G_K$ over a field of
characteristic $p$ is \emph{totally odd} if its determinant
takes the value $-1$ on every complex conjugation. This
condition is automatic for $p=2$. We give $\bF_p$ the
discrete topology.

\begin{thm}\label{main}
Let $K$ be a real quadratic field and let $p$ be any prime.
Every continuous absolutely irreducible totally odd
representation
\[
           \br:G_K\longrightarrow\GL_2(\bF_p)
\]
is the reduction of the Galois representation associated
to a regular algebraic cuspidal Hilbert eigenform over $K$.
\end{thm}

Write $\mathsf S(K)$ for this assertion. It is the weak
form of Serre's conjecture. The prime-to-$p$ conductor of
$\br$ is arbitrary, including the unit ideal. The conclusion
is an existence assertion, with the weight and level of
the eigenform left free. We allow Tate twists in the regular
algebraic normalization. Precisely, the conclusion is that
$\br\simeq\bar\rho_f\otimes\bar\eps_p^{\,m}$ for an integer $m$ and a
cuspidal Hilbert eigenform $f$ of paritious weight with all weights at
least two. The more precise weight problem
over totally real fields is discussed in \cite{BDJ}.

\begin{rem}\label{intro:depend}
The Riemann hypothesis for Dedekind zeta functions
\cite[Theorem~1.1]{OAI} enters the proof once, in
Proposition~\ref{comparison:odd}. It is needed only for fields which are
Galois over $\Q$, unramified outside two and three, with group a finite
subgroup of $\Sp_4(\bF_2)$. In
\S\S\ref{reduction:types3}--\ref{reduction:last} the coefficient primes
three, five and seven occur in rank four, below the bound
$\ell\ge2(n+1)$ in several statements of \cite{BLGGT}. The statements
we use hold for every odd $\ell$ under the adequacy hypothesis. This is
explained in Appendix~\ref{app:small}.
\end{rem}

Over $\Q$, the conjecture originated in Serre's questions about
modular eigenvalues modulo a prime and was subsequently refined by
his predictions for weight, level and character
\cite[Section~3, Problem~1]{Ser1}, \cite{Ser2}.
The lifting theorems of Wiles, Taylor--Wiles and Skinner--Wiles,
together with potential modularity, laid the foundations for its proof
\cite{Wil,TW,SW,Tay}.

An essential step in this development was the construction of
compatible systems containing a given representation. Dieulefait proved such an existence theorem over $\Q$,
in its original crystalline range, using potential modularity and
descent \cite[Theorem~1.1]{Die}. This permits a change of residual
characteristic while retaining a single characteristic-zero compatible
system. The method was used to establish cases of the Fontaine--Mazur
conjecture and small-level cases of Serre's conjecture
\cite{Die07,KW0}. Khare and Wintenberger subsequently
proved Serre's conjecture in full generality \cite{KW1,KW2},
with Kisin's two-adic modularity lifting theorem providing the final
dyadic input \cite{Kis2}. Later lifting theorems permit shorter
versions of this proof, as in Dieulefait--Pacetti \cite{DP}.

Over a real quadratic
field, one difficulty with such a strategy is the dependence
of the final ramification problem on the field. For example,
even if the conductor over $K$ has been reduced to one,
the contribution of the discriminant of $K$ to absolute
discriminant bounds remains. Demb\'el\'e, Dieulefait, Freitas
and Pacetti \cite{DDFP} combine congruences with an analysis
of small discriminant fields. We use their construction of
the initial systems and of an auxiliary prime. We then
pass to dimension four over $\Q$, where we can remove the
primes of the quadratic discriminant together with the
original conductor primes.

\subsection{A ramification problem over the rationals}
Let $\eps_\ell$ be the $\ell$-adic cyclotomic character.
At three put
\[
     \TT=\theta\oplus\theta^2\oplus\theta^3\oplus\theta^4 ,
\]
where $\theta$ is any character of tame inertia of order
five. This type is independent of the choice of $\theta$.
Frobenius permutes the four lines transitively since $3$
has order four modulo five. In particular these lines
force absolute irreducibility, even upon reduction in
any characteristic other than five or three.

Let $\mathcal Y$ consist of continuous representations
\[
          Y:G_\Q\longrightarrow\GSp_4(\bQ_2)
\]
satisfying the following conditions.
\begin{enumerate}
\item The multiplier is $\eps_2^{-3}$, and $Y$ is
unramified outside two and three.
\item At three the inertia representation is $\TT$ and
the monodromy is zero.
\item At two the representation is potentially crystalline
with four distinct Hodge--Tate weights.
\item The polarized pair $(Y,\eps_2^{-3})$ is automorphic
over a finite totally real Galois extension of $\Q$.
\end{enumerate}
We use automorphy of polarized pairs in the normalization
of \cite[\S2.1]{BLGGT}. In dimension four the multiplier
$\eps_\ell^{-3}$ corresponds to the trivial automorphic
polarizing character.

\begin{thm}[Reduction to dimension four]\label{reduction:main}
If $\mathsf S(K)$ fails for some real quadratic field $K$,
there is a $Y\in\mathcal Y$ for which $(Y,\eps_2^{-3})$
is not automorphic over $\Q$.
\end{thm}

\begin{thm}[Automorphy criterion]\label{comparison:target}
For every $Y\in\mathcal Y$ the pair $(Y,\eps_2^{-3})$
is automorphic over $\Q$.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{main} from Theorems~\ref{reduction:main} and~\ref{comparison:target}]
If $\br$ were a counterexample, Theorem~\ref{reduction:main} would
produce a member of $\mathcal Y$ contradicting
Theorem~\ref{comparison:target}.
\end{proof}

The criterion allows a self-twist by the character of
$\Q(\sqrt2)$. This matters already in the reduction.
Induction from a quadratic field introduces a self-twist,
and for a ramified dyadic extension it is visible on
inertia. We may retain the dyadic type through every
subsequent change of characteristic.

\subsection{The congruences}
We explain why the reduction leads to this particular
type. For each change of characteristic we need two
facts. One is the existence of a lift with suitable
local invariants. The other is that automorphy of this
lift would imply automorphy of the representation from
which we started. The latter is a lifting theorem
applied to the \emph{source} of the congruence. We keep
the hypotheses for these two uses separate.

In \S\S\ref{reduction:systems}--\ref{reduction:aux} we prepare a
rank-two system over $K$. Two split places conjugate over
$\Q$ play asymmetric roles. We impose a high-order
inertial character at just one of them. This forces
independent residual images on the two summands of the
restriction to $G_K$ of the induced representation.
An inert auxiliary prime supplies a four-cycle that
survives in characteristic five, where $\TT$ would
lose its distinguishing characters. A change of weight
gives different gaps at the two real embeddings, so
induction is regular.

In the first four-dimensional congruence, in
characteristic three, we impose the type $\TT$ at
three. A calculation on a definite form of
$\mathrm{SO}_5$ supplies this local lift and the
crystalline lifts needed to remove the remaining
odd primes. The global argument in
\S\S\ref{reduction:types3}--\ref{reduction:last} uses
the potential diagonalizability theorem of Dieulefait
and Freitas \cite[Theorem~1.1]{DF} for regular
potentially crystalline representations.

\subsection{The final congruence at two}
Theorem~\ref{comparison:unique} identifies the reduction of $Y$
without reference to $K$. The main arithmetic point is
that the restriction imposed at three allows a bound
on the \emph{odd part} of the degree of the residual
field. An action on five cosets then determines the
group, and class field theory determines the representation.
It is induced from a ray character of a cyclic quartic
CM field and has image the affine group on five letters,
of order twenty.

We explain the lifting input in Appendix~\ref{app:global}.
The usual adequate-image theorem does not apply at two,
since the residual group has a quotient of order two.
Instead we use \cite[Theorem~10.1]{ALT}. Its two key
features here are the cyclic CM inducing field and an
element of prime order greater than the dimension with
distinct eigenvalues. An inertia generator at three gives exactly
such an element.

The construction in \cite[\S\S10--13]{ALT} first separates
the summands which remain irreducible after finite
restriction. It compares each with a cyclic induction
in characteristic zero over a soluble extension.
For the local comparison one orders the labelled
Hodge--Tate weights increasingly and averages the lists
entry by entry. For fixed weights, \cite[Theorem~1.2]{DF}
says that two potentially crystalline representations
connect after base change precisely when the Newton
polygons meet this averaged Hodge polygon at the same
integral ranks. The comparison realizes these contacts
by distributing the weights of an inducing character.
A congruence on a definite unitary group preserves the
contacts through normalized spherical Hecke operators
and gives the irreducibility required for lifting.

\subsection{Conventions}
All representations are continuous. We enlarge finite
coefficient fields as necessary and take reductions on
stable lattices. Residual representations are understood
up to semisimplification except when a lattice, a framed
lift or a local extension class is specified. We always
retain the actual local representation in a lifting
problem.

In \S\S\ref{reduction:systems}--\ref{reduction:last} we use arithmetic
Frobenius and call the cyclotomic character of weight
one, in keeping with the weight-two convention for
Hilbert forms. From \S\ref{comparison:residual} onwards we use
geometric Frobenius and count the cyclotomic character
as having Hodge--Tate weight $-1$, as in \cite{BLGGT}.
Thus one negates and reorders the lists of weights at
this transition. The Galois characters themselves are
unchanged. In particular $\eps_\ell^{-3}$ pairs weights
summing to $-3$ in the first convention and to $3$
in the second.

\section{Rank-two systems and lifting}\label{reduction:systems}
Fix a real quadratic field $K$ of discriminant $D$.
A system over a totally real field is a pure, regular, totally odd,
absolutely irreducible, strongly compatible rank-two system. We require
compatibility of the Frobenius-semisimplified Weil--Deligne
representations at every finite place, including a place above the
coefficient characteristic, and compatibility of labelled weights.
Its conductor support consists of the places where the common
Weil--Deligne representation is ramified or has nonzero monodromy.
We call the system good outside this support.
There its $p$-adic member is crystalline above $p$
and unramified at the other places. Weight two means labelled weights
$\{0,1\}$. Regular weights may include negative integers.

We write $\mathcal R\rightsquigarrow\mathcal R'$ when a congruence,
possibly followed by a finite character twist, has the property that
modularity of $\mathcal R'$ implies modularity of $\mathcal R$.
Each lifting theorem is applied to the actual old
characteristic-zero member. Finite twists preserve
modularity. Equality of good Frobenius polynomials and Chebotarev
then propagate modularity from one member to the whole system.

\subsection{Changing coefficients on a definite group}\label{reduction:coeff}
We use the same observation for a quaternion algebra and
a compact inner form of an orthogonal group. It allows us to
retain eigenvalues at some places above the coefficient
prime while changing the local representations at the others.

Let $\cO$ be the integers in a finite extension of $\Q_\ell$
with residue field $k$. Enlarge these fields when necessary.
Fix a level $U$ on a group compact at infinity modulo its
centre, and impose a central character if required. Suppose
the stabilizers in the finite double coset description of
algebraic modular forms are trivial, or central and acting
trivially with the prescribed central character. At a product
$J$ of level factors allow a coefficient module $V$ to
vary. Fix lattices in all the other coefficient factors and
write $S(V)$ for the space of forms. Let $\mathbb T$ be a
commutative algebra of Hecke operators acting integrally
and functorially in $V$. This includes operators at
unchanged places whose double cosets act integrally after
a fixed scalar normalization.

\begin{lem}\label{reduction:constituent}
Let $V$ and $V'$ be coefficient lattices at $J$.
Suppose a system of eigenvalues on $S(V)[1/\ell]$ reduces
to a character with kernel $\mathfrak m$ in $\mathbb T$.
There is a simple constituent $\sigma$ of $V\otimes k$
with $S(\sigma)_{\mathfrak m}\ne0$. For any $V'$ such that
$\sigma$ occurs in $V'\otimes k$, the same residual
character lifts to a system on $S(V')[1/\ell]$.
Here $\mathbb T$ acts on $S(V)$ and $S(V')$ through the same
operators.
\end{lem}
\begin{proof}
Evaluation at double coset representatives identifies
$S(V)$ with a finite direct sum of copies of $V$ tensored
with the fixed free factors. It is exact in $V$ and
commutes with reduction. A primitive integral eigenvector
has nonzero reduction. Apply the exact functor
$S(-)_{\mathfrak m}$ to a composition series, first for
$V\otimes k$ and then for $V'\otimes k$. This gives the
assertion about $\sigma$ and shows that
$S(V'\otimes k)_{\mathfrak m}\ne0$. The image of $\mathbb T$
on $S(V')$ is finite and torsion-free over $\cO$.
The Deligne--Serre lifting lemma \cite[Lemme~6.11]{DS}
now gives the desired system.
\end{proof}

Keeping a normalized operator in $\mathbb T$ preserves the
condition that its eigenvalue is a unit. One only needs
to find the constituent $\sigma$ as a subquotient.
In particular, no semisimplicity of the reduced
coefficient module is needed.

\subsection{Residual representations and the direction of lifting}
In odd residual characteristic we use \cite[Proposition~2.7]{DDFP}.
For a real quadratic field this gives modularity for
solvable projective image. In the nonsolvable case it
gives a nondihedral weight-two system lifting the given
representation, with determinant cyclotomic times a finite
totally even character. Here and below the references to
\cite{DDFP} are to its general lemmas on compatible systems,
with no restriction to the list of fields treated there.
It is important that the initial lift is available even
when $K=\Q(\sqrt5)$ and $\ell=5$. The exceptional projective
image is $\PGL_2(\F_5)$ with projective field containing
$K(\zeta_5)$. For $K\ne\Q(\sqrt5)$ this would give a cyclic
quotient of order four of $S_5$. In the exceptional case
over $\Q(\sqrt5)$ the input is \cite[Proposition~A.2]{DDFP},
which supplies both the lift and its compatible system.

\begin{lem}\label{reduction:sol}
Let $K$ be real quadratic. An absolutely irreducible
representation $G_K\to\GL_2(\bF_2)$ with solvable image
is modular.
\end{lem}
\begin{proof}
The projective image is dihedral with rotation group
of odd order by Dickson's classification. As in
\cite[Lemmas~10.1 and 10.2]{Die-FM}, the two eigenlines of
this group give an induction from a character of a
quadratic extension $L/K$. Take the Teichm\"uller lift of
the character. By weak approximation choose $x\in L^\times$
negative at precisely one of the two places over each
real place split in $L$. Multiply the lift by the
character of $L(\sqrt x)/L$. This preserves the reduction.
On induction, complex conjugation has opposite eigenvalues
at a split real place and exchanges the lines at a
nonsplit one. Thus the Artin lift is totally odd.
Automorphic induction gives a cuspidal Hilbert eigenform
$f$ of parallel weight one, as in the first part of the
proof of \cite[Proposition~10.3]{Die-FM}.

Here is a weight-raising argument independent of the
splitting of two. By Silliman's lifting of the Hasse
invariant \cite[Theorem~8.10]{Sil}, for sufficiently
large even $k$ there is a parallel weight-$k$ form
of level one and trivial character whose expansions at
all cusps are congruent to one modulo two. If $H^{\mathrm{uni}}$
is its unitary realization and $\mathfrak d_K$ the
different, put
\[
             H=|\Nm\mathfrak d_K|^{-k/2} H^{\mathrm{uni}} .
\]
By \cite[Proposition~4.21(1)]{Sil} this scalar gives
the stated congruence in the normalization of
\cite[(90)--(91)]{DK}, including when two ramifies.
Indeed on a component indexed by the ideal
$\mathfrak t_\lambda$ the normalization of a weight-$w$
expansion multiplies all coefficients by
$(\Nm\mathfrak t_\lambda)^{-w/2}$. These factors multiply
when forms are multiplied. Hence $fH$ and $f$ have the
same normalized coefficients on reduction. The form $fH$ has
parallel weight $k+1$, which is odd and at least three, so it is
paritious and regular. Here $f$ is
the normalized newform. Its first coefficient is one
and its ideal coefficients are integral by the Artin
$L$-series of the finite-image induction.

For $v$ away from two and the level, the second term
in the formula for $T_v$ acquires the factor $(\Nm v)^k$
by \cite[(97)]{DK}. This factor is one modulo two.
The nebentype is unchanged. The product therefore gives
a nonzero eigenvector on reduction in the lattice defined
by integral expansions. Lift the system of eigenvalues by
\cite[Lemme~6.11]{DS}. The residual characteristic
polynomials agree at all these places, so Chebotarev and
Brauer--Nesbitt give the asserted modularity.
\end{proof}

\begin{lem}\label{reduction:pass}
Let $\cR$ be a weight-two system over $K$ of determinant
$\eps\psi$ with $\psi$ of finite order. Let $\br$ be
its residue at a coefficient place above $\ell$. Suppose
$\br$ has a regular algebraic cuspidal Hilbert modular
lift. Then $\cR$ is modular in each of the following
cases.
\begin{enumerate}
\item $\ell$ is odd and $\br|_{G_{K(\zeta_\ell)}}$ is absolutely
irreducible.
\item $\ell=2$, the residual image is nonsolvable and two splits in $K$.
\item $\ell=2$, the residual image is nonsolvable and the
member of $\cR$ is potentially nonordinary at every dyadic place.
\item $\ell=2$, the residual image is nonsolvable, the member
of $\cR$ is potentially ordinary at every dyadic place
and the modular lift of $\br$ can be taken nearly ordinary.
\end{enumerate}
\end{lem}
\begin{proof}
In (1), use \cite[Lemmas~2.1 and 2.2(ii)]{DDFP}. The first
lemma allows arbitrary level in changing the weight to
two and preserves both the trace and the determinant
of the residue. The lifting theorem in the second lemma
then applies to the member of $\cR$.

For (2) use \cite[Theorem~8.0.3]{Tun} at the two completions
$\Q_2$. Any character twist in the conclusion is de Rham,
as one sees by taking the character line in the tensor
product with the dual of the modular realization. It is
algebraic by global class field theory.

For (3) and (4) use \cite[Lemma~2.3]{DDFP}. In (3), nonzero
monodromy would imply potential ordinarity by
\cite[Lemma~4.2]{DDFP}, so the representation
is potentially Barsotti--Tate. In (4) the weight-one line
over a finite Galois extension is unique and descends
to the original completion. Thus the representation is
nearly ordinary. The lifting theorem
\cite[Theorem~5.2.1]{All} requires no ordering of the
residual characters and permits them to coincide.
\end{proof}

\subsection{Prescribing local components}
Apart from the initial system and the auxiliary
congruence of \cite[Proposition~3.1]{DDFP}, there are just
two coefficient characteristics in which we need to construct a rank-two lift with new local
conditions. They are two and a split prime $h\ge13$.
At two the residual image will be nonsolvable. At $h$
the residual image on $G_{K(\zeta_h)}$ will be adequate
and absolutely irreducible. Thus
\cite[Theorem~4.2.1 and Remark~1.1.2]{EGPZ} apply in
both cases. Fix a totally odd de Rham determinant lifting
the residual determinant. At a finite set of places
containing the coefficient places and the ramification
of the residue and determinant, specify nonempty
compatible local components, of regular potentially
semistable type at the coefficient places. The theorem
gives a global lift on them unramified elsewhere.
It gives a lift whose local restrictions lie on the chosen unions
of components, and asserts neither purity nor potential modularity.
We obtain these from Proposition~\ref{reduction:dyadic} at two and from
the argument of the next paragraphs at $h$.

We spell out the component convention. Work geometrically,
enlarging coefficients as needed. Above $\ell$ fix a finite
Galois extension over which the local point becomes
semistable. Its inertial type is constant on its
component by the finite descent action. The analogous
assertion away from $\ell$ is \cite[Lemma~1.3.4(1)]{BLGGT}.
When the point has zero monodromy we may choose a
component on which monodromy vanishes identically, even
for scalar type. This is the union of components
described just before \cite[Theorem~3.3.8]{BG}, with the
same dimension also for fixed determinant. Thus a
potentially crystalline component is permitted in
\cite[Definition~2.1.2]{EGPZ}. Its image under
restriction, forgetting the determinant condition, lies
in a single crystalline component over the extension
of crystallinity. In particular potential
diagonalizability of one point suffices for all
points of this component by \cite[\S1.4]{BLGGT}.

At $h$ the lift will be crystalline and regular.
\cite[Theorem~1.1]{DF} gives potential diagonalizability.
It is then potentially modular and belongs to a strongly
compatible system by \cite[Lemma~2.6(ii)]{DDFP}. One may
also apply \cite[Corollary~6.4]{Die-PA} for potential
modularity. At two we need a statement allowing a
different choice of ordinary behaviour at each place.

\subsection{Mixed weight-two lifts at two}

At two we need a witness whose ordinary places can
be chosen independently. The following elementary
choice of a character on a pro-two Iwahori keeps the
central character fixed. Compare
\cite[Lemma~3.3.2]{Kis2} and the geometric choice
in \cite[proof of Proposition~4.1.2]{EGPZ}.

\begin{lem}\label{reduction:finitecusp}
Let $L/\Q_2$ be finite with uniformizer $\varpi$ and
residue field $k$. On the pro-two Iwahori subgroup
\[
  I^+=\left\{
   \begin{pmatrix}a&b\\ \varpi c&d\end{pmatrix}\in\GL_2(\cO_L)
                       : a,d\equiv1\bmod\varpi\right\}
\]
take $\eta(g)=\psi(\bar b+\bar c)$ for any nontrivial
additive character $\psi:k\to\{\pm1\}$. This character
is trivial on the centre and reduces to one. Every
irreducible smooth characteristic-zero representation
of $\GL_2(L)$ containing $\eta$ is supercuspidal.
\end{lem}
\begin{proof}
The two indicated entries add modulo $\varpi$ under
multiplication in $I^+$. Let $B$ be the upper triangular
Borel and $s$ the permutation matrix interchanging the
coordinates. Iwasawa decomposition and the finite
Bruhat decomposition give
\[
               \GL_2(L)=B I^+\ \sqcup\ B s I^+ .
\]
Indeed the diagonal residue group can be absorbed on
the left in either cell. In a principal series any
$\eta$-eigenfunction vanishes at $1$ and at $s$, since
$\eta$ is nontrivial on both the upper and the lower
unipotent subgroups of $I^+$. Thus it vanishes everywhere.
Taking the $\eta$-part is exact in characteristic zero,
so this excludes every subquotient of a principal series.
\end{proof}

\begin{prop}\label{reduction:dyadic}
Let $F$ be totally real and let $r:G_F\to\GL_2(\bQ_2)$
have determinant $\eps_2$ and nonsolvable residual image.
Assume $r$ is finitely ramified, has finite inertia away
from two and is potentially Barsotti--Tate above two.
Then $r$ is modular over a totally real Galois extension
disjoint from any given finite extension of $F$.
\end{prop}
\begin{proof}
Choose $B/F$ as in \cite[Proposition~6.7]{Tho},
avoiding also the residual field. We have over $B$ an
everywhere unramified parallel-weight-two cuspidal
witness of trivial central character, ordinary at all
dyadic places. Here we take the dual of the Galois
representation in the convention of \cite{Tho}.
It has determinant $\eps_2$ and the same reduction,
since the determinant is one on reduction.
We may make $[B:\Q]$ even by including
the compositum with a totally real quadratic extension
of $F$ disjoint from $B$ and all the avoidance data. The residual image is unchanged. Let $J$ be
the set of dyadic places of $B$ where $r$ is potentially
ordinary and $J'$ its complement above two.

Transfer to the totally definite quaternion algebra
split at all finite places. Use maximal compact level
except at one odd place $v_0$ where we take principal
congruence level. Write $\br$ for the residue of $r$.
Choose $v_0$ outside all ramification sufficiently large with
$\br(\Frob_{v_0})$ having distinct eigenvalues, by
Dickson and Chebotarev. The stabilizers modulo the
centre are trivial by \cite[(3.1.2)]{Kis2}. At each
$v\in J'$ take level $I^+$, first with trivial character,
then with the character of Lemma~\ref{reduction:finitecusp}.
It is trivial on the local central intersection, so the
global central character stays trivial. In Lemma~\ref{reduction:constituent} keep the good Hecke
operators away from two and $v_0$, and also the spherical
operators $T_v$ for $v\in J$. The latter are integral in
weight two and act functorially because only the factors
in $J'$ vary. The two coefficient
modules agree on reduction.
We obtain a characteristic-zero eigenform with the same
residual system, including the unit eigenvalues at $J$.
Comparison away from two and $v_0$ identifies the
residual representation with $\br|_{G_B}$. Its
irreducibility excludes norm characters.

The resulting witness is unramified and ordinary at
$J$. Indeed the weight-two spherical eigenvalues
there remain units. The crystalline Frobenius then has
a unit root, giving ordinarity by weak admissibility.
At $J'$ the local factors are supercuspidal by
Lemma~\ref{reduction:finitecusp}. Local--global compatibility \cite{Ski}
therefore gives potential Barsotti--Tate reduction and
potential nonordinarity. An ordinary line over a finite
Galois extension would be unique by its larger weight
and descend, contradicting irreducibility of the Weil
parameter. At $v_0$ monodromy is zero. Otherwise the
Frobenius eigenvalues have ratio $\Nm v_0$ or its
inverse, impossible on reduction by the choice of $v_0$.

By \cite[Lemma~A.2.1]{BLGGT} take a soluble totally real
Galois extension of $B$ disjoint from the residual field
making both representations Barsotti--Tate at two,
unramified at all odd finite places and residually
trivial at all dyadic places. The witness stays cuspidal
by residual irreducibility. The two determinants agree
in the weight-two normalization and their ordinary loci
coincide. Apply \cite[Proposition~3.2.9]{Kis2} with
$\Sigma=\varnothing$, $\psi=1$ and small auxiliary level
at an odd place of distinct residual Frobenius eigenvalues
as above. Descend to $B$ by \cite[Lemma~2.2.2]{BLGGT}.
\end{proof}

\subsection{Descent with a prescribed completion and compatibility}\label{reduction:completion}

We use the following argument in dimensions two and four.
It is useful that a global descent can preserve a
specified local field, even when the field of potential
automorphy has large local degree. The compatible system
construction by potential modularity and descent goes back
to Dieulefait \cite[Theorem~1.1]{Die}. See also
\cite[Proposition~9.2.1 and Remark~9.2.2]{Sno} and
\cite[proof of Lemma~2.6]{DDFP} for the rank-two argument.

\begin{lem}\label{reduction:compat}
Let $W$ be a regular polarized $\ell$-adic representation
of dimension $n=2$ or $4$ over a totally real field
$F$, with multiplier $\eps_\ell^{1-n}$ up to a Tate twist.
Suppose the polarized pair is automorphic over a finite
totally real Galois extension $T/F$, that $W$ remains
absolutely irreducible there, and that $T$
is linearly disjoint over $F$ from the field cut out by
the component group of its algebraic monodromy group.
\begin{enumerate}
\item For every finite place $v$ of $F$ there is an
intermediate field $E$ over which $W$ is automorphic
with a place above $v$ having completion $F_v$.
\item The representation belongs to a pure compatible
system, with the same Frobenius-semisimplified
Weil--Deligne parameters also at places dividing the
coefficient characteristic. In rank two every member
of this system is absolutely irreducible.
\end{enumerate}
\end{lem}
\begin{proof}
Make the Tate twist in the statement. For (1) choose
a place of $T$ over $v$ and write $D_v$ for its
decomposition group. This group is soluble since it
is a finite local Galois group. Hence $E=T^{D_v}$
has the required properties by \cite[Lemma~2.2.2]{BLGGT}.
The assertion on completions follows from the definition
of the decomposition group.

For (2) use the proof of \cite[Theorem~5.5.1]{BLGGT}
from the point where the field denoted $F'$ there
has been chosen. The lower bound on $\ell$ and the
cyclotomic hypothesis in that theorem are used to
obtain potential automorphy with disjointness. Here
$T$ already has these properties. To recall the argument,
one descends to the fixed fields of soluble subgroups
and combines the resulting systems by the Brauer
identity for the trivial character of $\Gal(T/F)$,
including the character twists. Disjointness and
independence of the component group
\cite[Lemma~5.3.1]{BLGGT} allow one to do this separately
for each irreducible constituent over $T$. The Mackey
calculation in the cited proof gives self-pairing one
for each resulting virtual representation. Its positive
dimension fixes the sign. This produces the system
and gives purity and compatibility away from the
coefficient prime.

At the place of $E$ in (1), every member restricts
to the corresponding member of the automorphic system
over $E$, by comparison of good polynomials and
Chebotarev. In rank two one can apply
\cite[Theorem~1 and equation~(1)]{Ski} directly.
In general take a quadratic CM extension of $E$ split
at this place and disjoint from the field cut out by
the component group of $W|_{G_E}$. The restriction of
$W$ remains irreducible, so the base change is cuspidal.
The normalized multiplier gives a cohomological
conjugate self-dual representation. Thus
\cite[Theorem~1.1]{Car} gives compatibility including
monodromy at the coefficient prime. The completion
is unchanged, and the labelled weights agree by
the same restriction. Undo the twist.

In dimension two a reducible member would be a sum
of two geometric characters. Over a totally real field
each is a Tate twist of a finite character, by the
unit theorem applied to its local algebraic weights.
Purity forces the two twists to be equal, contradicting
regularity.
\end{proof}

In Proposition~\ref{reduction:dyadic} we apply this lemma with
$n=2$ after twisting by $\eps_2^{-1}$ and including
the component field in the avoidance data. In particular
the choice of ordinary places creates no additional
compatibility condition. We will apply the same lemma
to the symplectic lifts of \S\ref{reduction:lifting}.

\section{Local lifts with cyclotomic determinant}\label{reduction:dyadicchoices}

We first deal with the odd places when the coefficient
prime is two. A lift with nonzero monodromy would
obstruct the subsequent changes of characteristic. The
following refinement of \cite[Lemma~4.9]{DDFP} avoids it.

\begin{lem}\label{reduction:tame}
For a finite extension $F/\Q_\ell$ with $\ell\ne2$, every
continuous $\br:G_F\to\SL_2(\bF_2)$ has a lift of
determinant $\eps_2$ with finite inertia. We may choose
an unramified lift when $\br$ is unramified. If $\br$
is ramified and reducible, we may choose distinct
inertia characters.
\end{lem}
\begin{proof}
For irreducible $\br$ the proof of \cite[Lemma~4.9]{DDFP}
gives an induction from a quadratic extension with
finite inertia. If the diagonal characters are distinct,
say $\alpha,\alpha^{-1}$, the extension splits since
$H^1(G_F,\alpha^2)=0$ by local duality and the Euler
characteristic formula. Take the Teichm\"uller lift of
$\alpha$ and its inverse times $\eps_2$. In the ramified
case the two inertia characters are distinct. An
unramified representation can always be lifted by lifting
its Frobenius matrix and correcting the determinant.

The remaining case is a ramified extension of the trivial
character by itself. Write its upper entry as an additive
character $c$. It factors through the tame quotient, with
only pro-two tame inertia acting. Let $\tau$ generate that
inertia and let $\Phi$ be arithmetic Frobenius. Write $Q$
for the residue cardinality and choose integral lifts $n,x$
of $c(\tau),c(\Phi)$, respectively. Then $n$ is a unit.
Choose $i^2=-1$ and take
\[
  T=\begin{pmatrix}i&n\\0&-i\end{pmatrix},\qquad
  C=\begin{pmatrix}1&0\\-2i/n&-1\end{pmatrix}.
\]
The identities $T^2=-I$, $C^2=I$ and $CTC^{-1}=-T$
allow both Frobenius actions. Put $e=0$ for
$Q\equiv1\bmod4$, and $e=1$ otherwise. Set
\[
  \rho(\tau)=T,\qquad
  \rho(\Phi)= C^e(aI+(x/n)T),\qquad
  a^2=(-1)^e Q-(x/n)^2.
\]
These matrices have determinants $1,Q$ and satisfy the
tame relation since $T^Q=(-1)^eT$. The root $a$ is
integral, $C$ reduces to the identity, and in the residue
field $\bar a+\overline{x/n}=1$ by squaring. Thus
$\rho(\Phi)$ reduces to the required unipotent matrix,
including its upper entry. The matrices define a continuous
representation since they preserve a lattice and $T$ has
order four. Its inertia eigenvalues are $i,-i$.
\end{proof}

\subsection{Lifting an extension without changing the determinant}

We will prescribe even the ramified parts of the two
ordinary characters. The unramified parts can absorb
the obstruction to lifting a given extension class.

\begin{lem}\label{reduction:ordinary}
Let $F/\Q_p$ be finite. Suppose a local residue is an
extension of $\bar\mu^{-1}$ by $\bar\eps_p\bar\mu$.
Let $\mu$ be a potentially crystalline lift of $\bar\mu$
with all labelled weights nonnegative. Suppose that
$\mu^2$ is nontrivial on inertia. For some unramified
$\nu$ reducing to one, there is a potentially crystalline
lift of the given extension with characters
\[
                 \eps_p\mu\nu,\qquad (\mu\nu)^{-1}
\]
on the line and quotient respectively. If $\mu$ is
crystalline the lift is crystalline.
\end{lem}
\begin{proof}
Use a finite coefficient field $E$ with integers $\cO$,
uniformizer $\pi$ and residue field $k$, enlarging as
necessary. Write $T=\cO(\eps_p\mu^2\nu^2)$,
$\rho=\mu^{-2}\nu^{-2}$ and $V=T[1/p]$. Every lift
of the extension class to $H^1(F,T)$ suffices.
Indeed $H^0(F,V)=H^2(F,V)=0$ by the weights and the
condition on $\mu^2$. The local Euler characteristic
formula and \cite[Corollary~3.8.4]{BK} give
\[
            \dim_E H^1(F,V)= [F:\Q_p]=
                         \dim_E H^1_f(F,V),
\]
since all weights of $V$ are strictly positive.
Restricting a finite class to any field where the
characters are crystalline gives a crystalline extension.
Indeed the weights and the vanishing of $H^0$ and $H^2$ are
unchanged by restriction, and restriction preserves the finite
part.

If $\bar\mu^2\ne1$, the obstruction group $H^2(F,T)$
vanishes by Tate duality. Otherwise write
$c\in H^1(F,k(1))$ for the given class. For fixed
$\nu$, let $d$ generate the ideal of the differences
$\rho(g)-1$. By local duality the image of $H^1(F,T)$
in $H^1(F,k(1))$ is the annihilator of the line in
$H^1(F,k)$ spanned by
\begin{equation}\label{reduction:leading}
                  g\longmapsto
                  \frac{\rho(g)-1}{d}\bmod\pi .
\end{equation}
Indeed the boundary into $H^2(F,T)[\pi]$ is dual to
the boundary from the invariants of $(E/\cO)(\rho)$
modulo $\pi$ into $H^1(F,k)$. These invariants are
generated by $1/d$ modulo $\cO$, whose boundary for
multiplication by $\pi$ is exactly \eqref{reduction:leading}.
One can use $\cO$-linear Tate duality, or compose the
residue pairing with the trace to $\F_p$ and test all
multiples of the generator.

Let $d_0$ generate the nonzero ideal obtained using
only inertia. This is independent of $\nu$.
If $c$ pairs trivially with the unramified line, take
$\rho(\Frob)$ at a fixed Frobenius lift such that
$0<v_p(\rho(\Frob)-1)<v_p(d_0)$. Then \eqref{reduction:leading}
is unramified. Otherwise take
$\rho(\Frob)=1+d_0 a$, with $a\in\cO$. With $d=d_0$
the characters \eqref{reduction:leading} vary by all unramified
characters as $\bar a$ varies, so one of them annihilates
$c$. Both choices can be made by taking a square root
reducing to one in a finite extension to specify $\nu$
on Frobenius. Scalar extension preserves the calculation
with the same generator of the extended ideal. This proves
the lemma.
\end{proof}

\subsection{Weight two at the dyadic places}

\begin{lem}\label{reduction:unsplit}
Let $F$ be a completion of a real quadratic field
at two. Every determinant-one local residue has a
potentially Barsotti--Tate lift of determinant $\eps_2$
and weights $\{0,1\}$. For an irreducible residue one
can take a crystalline lift, and every such
potentially Barsotti--Tate lift is potentially
nonordinary. For a reducible residue one can take
an ordinary lift retaining any chosen residual line.
\end{lem}
\begin{proof}
For irreducible residue and $[F:\Q_2]=2$ this is
\cite[Lemma~4.8(ii)]{DDFP}. For $F=\Q_2$ wild inertia
acts trivially by normality, and the two tame
characters are exchanged by squaring. They are the
nontrivial cubic characters, by the determinant.
Induce from the unramified quadratic extension a
crystalline character with labelled weights zero and
one. The two assignments give the two possible
inertial exponents modulo three, and one can choose
the unramified value to lift the given one. Correct
the determinant by an unramified inverse square root
reducing to one. An ordinary line over a finite
Galois extension would be unique by its weights,
so would descend and give a residual line by
saturated intersection.

For reducible residue write the characters on the
chosen line and quotient as $\bar\mu,\bar\mu^{-1}$.
Multiply the Teichm\"uller lift of $\bar\mu$ by a
finite character of two-power order greater than
two on the units. Such characters exist by the
structure of the principal units. The resulting
weight-zero character satisfies the hypotheses of
Lemma~\ref{reduction:ordinary}, giving the lift.
\end{proof}

For the reducible case take the potentially crystalline
component through this point. It is potentially ordinary
throughout. Indeed, after restriction to a field of
crystallinity, ordinarity in weight two is equivalent
to contact at rank one for the dual representation,
whose weights in the convention of \cite{DF} are
$0,1$. This follows from \cite[Proposition~2.1]{DF}.
The restriction of the component lies in a single
crystalline component, so \cite[Proposition~2.3]{DF}
applies after trivializing the reductions. The unique
ordinary line descends to the original completion.

\section{From two dimensions to four}\label{reduction:aux}

Suppose that $\mathsf S(K)$ fails. A counterexample in
odd characteristic gives a nonmodular nondihedral weight-two
system by \cite[Proposition~2.7]{DDFP}. In characteristic two
the image is nonsolvable by Lemma~\ref{reduction:sol}. A character
twist makes the determinant one since the determinant has
odd order. Use the prescribed lifting theorem with determinant
$\eps_2$, Lemma~\ref{reduction:unsplit} at two and
Lemma~\ref{reduction:tame} elsewhere. Proposition~\ref{reduction:dyadic}
and Lemma~\ref{reduction:compat}
give a weight-two system. It is nonmodular because the
original residue was. If any member were dihedral, its
quadratic self-twist would persist throughout the system
by compatibility. Induction at the original coefficient
prime would give a solvable residual image, a contradiction.

We can now treat both cases together. Remove the odd-order
part of the finite determinant by a twist, leaving
determinant $\eps\psi$ with $\psi$ of two-power order.
This twist is reversible.

The three congruences over $K$ will be
\begin{equation}\label{reduction:route}
  \mathcal R
     \overset{N}{\rightsquigarrow}\mathcal R_\lambda
     \overset{2}{\rightsquigarrow}\mathcal R_{\rm fin}
     \overset{h}{\rightsquigarrow} r .
\end{equation}
The superscripts indicate coefficient characteristics.
First we introduce an order-$N$ character at just one
place $\lambda$ above a split rational prime $t$.
This permits the change at two, where we arrange
finite inertia away from two and make the determinant
exactly cyclotomic. At $h$ we separate the two weight gaps and
introduce an order-$h$ character above an inert prime
$u$. After induction, the two pairs of characters at
$u$ will form one Frobenius orbit.

\begin{prop}[Auxiliary split prime]\label{reduction:protect}
Fix a finite set $S$ of rational primes containing $2,3$,
the divisors of the discriminant of $K$ and the conductor
primes of the system. There is a congruence in an arbitrarily
large prime characteristic $N>\max(S\cup\{5\})$ to a nonmodular
weight-two system of the same determinant. Its only new
conductor prime is one place $\lambda$ over a split prime
$t>N$. At $\lambda$ it has an unramified quadratic induction
with inverse inertia characters of order $N$.

As long as this type is retained and the conductor is
supported over $S$ and at $\lambda$ itself, the residual
images in characteristics in $S$ are nonsolvable. In odd
characteristic their cyclotomic restrictions are adequate.
\end{prop}
\begin{proof}
Apply \cite[Proposition~3.1]{DDFP}. To impose any lower bound
on $N$ one may first enlarge $S$. We recall the two
features of the construction that we shall use again.
The prime $\lambda$ splits in the maximal elementary
quadratic extension of $K$ unramified outside $S$ and
infinity, $t\equiv-1\bmod N$, and the original residual
Frobenius at $\lambda$ has eigenvalues $a,-a$. Writing
$\delta=\eps_N\psi$, one uses the lift
\begin{equation}\label{reduction:two-cycle}
 T=\begin{pmatrix}\zeta_N&0\\0&\zeta_N^{-1}\end{pmatrix},
 \qquad
 \Phi=\begin{pmatrix}0&\alpha\\\alpha&0\end{pmatrix},
 \qquad \alpha^2=-\delta(\Frob_\lambda),\quad\bar\alpha=a .
\end{equation}
The conjugate prime stays unramified.

In every characteristic in $S$ the two inertia lines
remain distinct and Frobenius exchanges them. This forces
irreducibility. The projective element of order $N>5$
rules out $A_4,S_4,A_5$. In a dihedral image the quadratic
quotient would be unramified outside $S$ since the inertia
at $\lambda$ has odd order. But then $\lambda$ would split
in the inducing field, contrary to the exchange of the
lines. Dickson's classification gives nonsolvability and
the perfect derived subgroup survives cyclotomic restriction.
The order-$N$ element also excludes the small exceptions
in \cite[Proposition~A.2.1]{BLGG}.
\end{proof}

\subsection{Finite inertia away from the coefficient prime}

We shall use the fact that a rank-two inertial type
consisting of two distinct characters forces zero
monodromy. Indeed the monodromy operator is nilpotent
and commutes with the type, whose endomorphism algebra
is diagonal.

Choose a prime $h\ge13$ split in $K$, with
$h\equiv1\bmod4$, away from $D$ and the conductor
of the initial system. Include $h$, $2,3,5,7$,
the primes dividing $D$ and all conductor primes
in $S$. Use Proposition~\ref{reduction:protect} with
$N>5040$, and write $t$ for the norm of $\lambda$.

\begin{lem}\label{reduction:good}
There is a nonmodular system of determinant $\eps$,
of weight two, good at $h$ and the conjugate of $\lambda$, retaining
the type at $\lambda$ and having zero monodromy at
every place. The residual image conclusions
of Proposition~\ref{reduction:protect} still hold at all
primes in $S$.
\end{lem}
\begin{proof}
After introduction of $\lambda$, pass to characteristic
two. The residue is nonsolvable with determinant one.
Take exact cyclotomic
determinant and the finite inertia lifts of
Lemma~\ref{reduction:tame} at odd places, taking unramified
conditions wherever possible except at $\lambda$.
Retain the type there. Its distinct
characters of odd order survive. Lift the two
off-diagonal entries of Frobenius in their eigenbasis
with product $-t$. At $h$ use the good conditions.
In particular no Steinberg place away from two is
needed. We use prescribed lifting and the potential
modularity and compatibility arguments of
Section~\ref{reduction:systems} at each step.

At all dyadic places take weight-two lifts of
Lemma~\ref{reduction:unsplit}, keeping the ordinary component
at each place with reducible residue.
Proposition~\ref{reduction:dyadic} applies even when exactly
one of two dyadic places is ordinary. At odd places a
ramified reducible case of Lemma~\ref{reduction:tame}
has two distinct inertia characters, so monodromy
is zero. A locally irreducible residue excludes
any monodromy line. At unramified places
leave the place outside the deformation problem.

For the backward implication at split two use
Lemma~\ref{reduction:pass}(2). In the remaining cases there
is a single dyadic place. If the old weight-two
member is potentially nonordinary, any regular
modular witness suffices by Lemma~\ref{reduction:pass}(3).
If it is potentially ordinary, its unique
ordinary line descends. Saturated intersection gives a residual
line, so we chose an ordinary lift. If modular, it
would give a nearly ordinary witness. Indeed it is
potentially crystalline, so its local automorphic
component becomes unramified after finite base change
by local--global compatibility. Apply
\cite[Theorem~2.1.1(7)]{BLGGT}. One can also first kill
the finite type by soluble base change, apply that
assertion and the ordinary lifting theorem there
and descend by \cite[Lemma~2.2.2]{BLGGT}. Equivalently one
can now apply Lemma~\ref{reduction:pass}(4). Thus in every
case the new system is nonmodular. The only place
outside $S$ in its conductor is still $\lambda$.
\end{proof}

\subsection{An auxiliary inert prime}

Keep $h$ and the auxiliary places already chosen.
The conclusions about residual images
of Proposition~\ref{reduction:protect} continue to hold for
$\ell\in S\setminus\{h\}$ if an additional prime $u$ outside
$S\cup\{t,N\}$ enters the conductor with inertia of order $h$.
Indeed a dihedral quadratic quotient is necessarily unramified
at $u$, as the inertia has odd order. This is the only issue
in using the same quadratic splitting condition.

\Needspace{4\baselineskip}
\begin{lem}\label{reduction:indep}
For $\ell=h$ in Lemma~\ref{reduction:good}, and for $\ell=3$ there
or after the additional change just described, suppose that
the determinant is $\eps_\ell$.
Let $\br$ be the corresponding rank-two residue, and
$\br^s$ its conjugate by $s\in G_\Q\setminus G_K$.
After a choice of basis, the image of
$G_{K(\zeta_\ell)}$ under $(\br,\br^s)$ contains
\[
           \SL_2(k)\times\SL_2(k)
\]
for a finite field $k$ of characteristic $\ell$ and
cardinality at least nine. Both projective images
on $G_K$ in this basis lie in $\PGL_2(k)$.
The quotient of the joint image by this product
has order prime to $\ell$.
\end{lem}
\begin{proof}
Dickson's theorem, nonsolvability and the order-$N$
element give projective image $\PSL_2(k)$ or
$\PGL_2(k)$ on $G_K$. We may take the same basis
for the conjugate representation. The perfect derived
group in either projection on $G_{K(\zeta_\ell)}$ is
$\SL_2(k)$. Indeed the projective commutator is
$\PSL_2(k)$, all actual commutators have determinant
one and belong to $\SL_2(k)$ since scalar factors
cancel. The perfect group $\SL_2(k)$ has no subgroup of
index two.

The conjugate of $\lambda$ is unramified in the system, so
$\br^s$ is trivial on the inertia group at $\lambda$, whereas $\br$
maps it onto a group generated by an element $z$ of order $N$. Thus
inertia at $\lambda$ has image generated by $(z,1)$. The normal subgroup of the first
projection coming from the kernel of the second therefore
has a nontrivial projective intersection with
$\PSL_2(k)$, since $N$ is odd. Simplicity, followed by
taking commutators, gives the whole first copy of
$\SL_2(k)$. At the conjugate place we get the second.
The quotient in each projection has order
prime to $\ell$, being built from scalars and a group
of order at most two.
\end{proof}

\begin{prop}\label{reduction:start}
There is a nonmodular rank-two system $r$ over $K$ with
determinant $\eps_\ell$. It retains the finite inertial types
and zero monodromy of Lemma~\ref{reduction:good} except at
one new prime $u>7$ inert in $K$.
It has regular weights summing to one at each
embedding, with different gaps at the two embeddings.
At $u$ it has an induced type with inverse inertia
characters of order $h$, where $u$ has order four
modulo $h$. Lemma~\ref{reduction:indep} applies at $3$.
\end{prop}
\begin{proof}
Start with the system of Lemma~\ref{reduction:good}.
Choose $i\in\F_h^\times$ of order four. Since
$K$ and $\Q(\zeta_h)$ are disjoint, take
$s\in G_\Q\setminus G_K$ with $\bar\eps_h(s)=i$.
The matrix $\br(s^2)$ is scalar times a matrix
$A\in\GL_2(k)$. Choose $B\in\SL_2(k)$ such that
$BA$ has trace zero, for instance by taking an
anti-diagonal matrix of the prescribed determinant
for $BA$. Take $g\in G_{K(\zeta_h)}$ with
$\br(g)=B$ and $\br(sgs^{-1})=1$ by
Lemma~\ref{reduction:indep}. Then
\[
       \br((gs)^2)=B\br(s^2)
\]
has trace zero and determinant $-1$. Its eigenvalues
are $1,-1$. By Chebotarev in a finite Galois quotient
recording the residue, both fields and the cyclotomic
action, choose a rational prime $u>7$ outside
$S\cup\{t,N\}$ and all ramification with Frobenius
conjugate to $gs$.
It is inert in $K$, $u\equiv i\bmod h$ and at the
prime of norm $u^2$ the residual Frobenius has the
two stated eigenvalues. One may choose the prolongation
so that Frobenius is $gs$ in the quotient.

In characteristic $h$ use the same local construction
as at $\lambda$ in \eqref{reduction:two-cycle},
now with norm $u^2\equiv-1\bmod h$ and inertia of
order $h$. Keep the old components at all other
places away from $h$, including the dyadic
choices of Lemma~\ref{reduction:good} and the type at
$\lambda$.

At both places above $h$ the completion is $\Q_h$.
Take crystalline lifts of determinant $\eps_h$ with
different weight gaps. At either place there are
arbitrarily large gaps available. For a reducible
restriction write the quotient as $\bar\mu^{-1}$.
Choose a crystalline lift $\mu$ of large positive weight
in the required class modulo $h-1$, using the
unramified parameter to lift the
remaining value. Lemma~\ref{reduction:ordinary} gives the
desired extension. For an irreducible restriction write
it as induction of a tame character from the
unramified quadratic extension. Its inertial exponent
$j$ in niveau two satisfies $j\equiv1\bmod h-1$
by the determinant. Take crystalline character weights
$a,1-a$ with
\[
                       a+h(1-a)\equiv j\bmod h^2-1 .
\]
This linear congruence is solvable and $a$ may
be changed by arbitrary multiples of $h+1$,
so take $a$ arbitrarily large.
Choose the unramified value to lift the given
character, induce, and correct the determinant by
an unramified square root reducing to one. The two
types of lifts are potentially diagonalizable
by \cite[Lemma~1.4.3(1)]{BLGGT}, after quadratic
restriction for the induced one.

The residual image conditions at $h$ hold by
Lemma~\ref{reduction:good}. Apply prescribed lifting and
potential modularity of Section~\ref{reduction:systems}.
The source at $h$ still has parallel weight two, so
Lemma~\ref{reduction:pass}(1) applies to it. This
gives the claimed nonmodular system. All new
ramification at $u$ has zero monodromy since
its two inertia characters are distinct.
\end{proof}

\subsection{Induction and adequacy at three}

Form the system
\[
             V_\ell=(\Ind_{G_K}^{G_\Q}r_\ell)\otimes\eps_\ell^{-2}.
\]
It has four distinct weights by the different gaps,
and multiplier $\eps_\ell^{-3}$.
For the alternating pairing, before twisting let a
representative $s$ of the other coset act by
$(x,y)\mapsto(y,r_\ell(s^2)x)$. Take coefficients
$1,\eps_\ell(s)^{-1}$ for the two area forms.
The system is good outside the discriminant of $K$
and the rational primes below the conductor of $r$,
with potentially
crystalline local representations at the matching
primes there and zero monodromy throughout. These
facts follow on restriction to $K$ at primes of
ramification in $K$ and by local induction elsewhere.
At $u$ tame inertia has four distinct characters of
order $h$ permuted cyclically by Frobenius, since
$u^2\equiv-1\bmod h$. At $t$ the inertia eigenvalues
are $1,1,\zeta_N,\zeta_N^{-1}$ for a primitive
$N$th root of unity.

The pair $(V_3,\eps_3^{-3})$ is nonautomorphic
by \cite[Lemma~2.2.4]{BLGGT}, since automorphy would
give automorphy of $r_3\otimes\eps_3^{-2}$.
The residue on the induced lattice at three is
absolutely irreducible on $G_{\Q(\zeta_3)}$.
Indeed $K\ne\Q(\sqrt{-3})$. On the index-two subgroup
$G_{K(\zeta_3)}$ the two planes are irreducible and
inequivalent by Lemma~\ref{reduction:indep}, and the other
coset interchanges them.

\begin{lem}\label{reduction:adequate3}
The image $H$ of $\overline V_3$ on $G_{\Q(\zeta_3)}$
is adequate.
\end{lem}
\begin{proof}
The normal subgroup $H_0=\SL_2(k)\times\SL_2(k)$
given by Lemma~\ref{reduction:indep} has index prime to three.
In fact it is generated by the $3$-elements of $H$,
since these generate each factor and all lie in $H_0$.
Its irreducible summands have dimension two. Thus
\cite[Theorem~1.2]{GHT} gives the spanning condition
for adequacy.

Write $U,U'$ for the two planes. On $\operatorname{End}(U)$
the first cohomology of $H_0$ vanishes by
\cite[Proposition~A.2.1]{BLGG} for the first factor
and perfectness of the second. The same holds for
$\operatorname{End}(U')$. On either off-diagonal
Hom space the central involution $(-1,1)$ acts
by $-1$, giving zero cohomology. Restriction to
$H_0$ now gives
$H^1(H,\operatorname{End}(\overline V_3))=0$.
Since three does not divide four, these conditions
give adequacy. The bound $|k|\ge9$ of Lemma~\ref{reduction:indep}
is used twice here: the group $\SL_2(k)$ is perfect, which fails for
$\F_3$, and the cited vanishing applies.
\end{proof}

\section{Symplectic lifts with prescribed local type}\label{reduction:types3}
We now work over $\Q$. At an odd prime the construction
has two stages. First an automorphic realization of the
given lift supplies a local point with a prescribed type
on a compact inner form of $\mathrm{SO}_5$. Then a global
deformation argument realizes the new point up to
component. In both stages we use the following consequence
of \cite[Theorem~1.1]{DF}.

\begin{lem}[Potential automorphy]\label{reduction:potential}
Let $W:G_\Q\to\GSp_4(\bQ_\ell)$ be finitely ramified
with multiplier $\eps_\ell^a$, $a$ odd, regular and
potentially crystalline at $\ell$, with $\ell$ odd. Suppose the residual image on $G_{\Q(\zeta_\ell)}$
is adequate. Then $(W,\eps_\ell^a)$ is automorphic over
a totally real Galois field which may be taken
linearly disjoint from any prescribed finite extension.
\end{lem}
\begin{proof}
Twist by $\eps_\ell^{(-3-a)/2}$ to make the multiplier
$\eps_\ell^{-3}$. The results used in this proof hold for every odd $\ell$
when the cyclotomic residual image is adequate. See
Appendix~\ref{app:small}, where the argument is given in every even
rank. By \cite[Theorem~3.1.2]{BLGGT} the
residual pair has an ordinary automorphic witness
of weight zero over a totally real Galois field $E$,
disjoint from the compositum of the avoidance field,
the residual field and $\Q(\zeta_\ell)$. The image on
the cyclotomic subgroup is unchanged by the twist
and by restriction. Take a further disjoint CM
quadratic extension of $E$ split above $\ell$, preserving
that image and avoiding $\zeta_\ell$. The base change
of the witness is ordinary and cuspidal, the latter
by residual irreducibility. By \cite[Theorem~1.1]{DF} the restriction of the given
lift at every place above $\ell$ is potentially diagonalizable.
Thus the ordinary residual witness allows us to apply
\cite[Theorem~1]{DG} to this lift. Descend by
\cite[Lemma~2.2.2]{BLGGT} and undo the twist.
\end{proof}

We will also use the following observation. Over a
CM extension on which such a pair is automorphic,
its automorphic representation has level potentially
prime to $\ell$. Indeed the same Tate twist gives
a cohomological conjugate self-dual representation
by the normalization of \cite[Theorem~2.1.1]{BLGGT}.
Now \cite[Theorem~1.1]{Car} identifies the monodromy
at $\ell$ with that on the Galois side, which is zero.
Twisting back preserves this vanishing. Thus it is
a potentially diagonalizable automorphic witness in the sense of
\cite[\S2.1]{BLGGT}.

\subsection{A local existence theorem}
One construction gives both the order-five type at
three and the crystalline lifts used at all subsequent
odd primes.

\begin{prop}\label{reduction:local3}
Let $p$ be odd. Let $V:G_\Q\to\GSp_4(\bQ_p)$ be finitely
ramified of multiplier $\eps_p^{-3}$, regular and
potentially crystalline at $p$, with adequate residual
image on $G_{\Q(\zeta_p)}$. For the actual restriction
$\overline V|_{G_{\Q_p}}$ there are regular potentially
crystalline symplectic lifts of multiplier $\eps_p^{-3}$
with either of the following conditions.
\begin{enumerate}
\item The lift is crystalline.
\item Its inertial type is that of a given bounded
irreducible four-dimensional Weil representation
into $\mathrm{Sp}_4(\mathbf C)$. In particular at
three one can take $\TT$.
\end{enumerate}
This also holds starting with a regular symplectic
automorphic pair $(V,\eps_p^{-3})$ over a totally
real field $E$ of even degree, with absolutely irreducible
reduction and a specified place $v_0$ with $E_{v_0}=\Q_p$.
In this case the local representation is the restriction
at $v_0$. In either case the weights can be taken
of the form
\[
             -a-3,\quad -b-2,\quad b-1,\quad a,
      \qquad a\ge b\ge0,\quad a\le2(p-1),\quad a+b\le3(p-1).
\]
\end{prop}

\subsection{Transfer to a compact orthogonal group}
Apply Lemma~\ref{reduction:potential}, avoiding both the
residual field with $\zeta_p$ adjoined and the
component field. Lemma~\ref{reduction:compat}(1) at $p$ gives
an automorphic realization over a totally real field
$E$ with the required completion and with absolutely
irreducible reduction. If necessary, double its degree
by composing with a real quadratic field split at $p$
and disjoint from the compositum of the chosen field
of potential automorphy and the residual field.
Residual irreducibility ensures cuspidality after this
base change. It therefore suffices to treat the last
assertion of Proposition~\ref{reduction:local3}. Write $\Pi$ for the corresponding
cuspidal representation over $E$.
The automorphic polarization is trivial, since the
Galois multiplier is $\eps_p^{-3}$ and the normalization
in \cite[Theorem~2.1.1]{BLGGT} includes $\eps_p^{1-4}$.
In particular $\Pi$ is self-dual.

We work with the inner form $A$ of the split
$\mathrm{SO}_5\simeq\mathrm{PGSp}_4$ over $E$
compact at every real place and split at every finite
place. It exists since $[E:\Q]$ is even, for example
using the quaternion algebra ramified precisely at
the real places. We recall explicitly the transfer
we use. A self-dual regular algebraic cuspidal
representation as above is of symplectic type.
In fact the two distinct two-dimensional real
parameters have odd exponents on the unit circle
in $\mathbf C^\times$, since the four infinitesimal
weights are distinct and in $\tfrac12+\Z$ and
the parameter is tempered at infinity. More precisely
$\Ind_{\mathbf C^\times}^{W_\mathbf R}(z/|z|)^m$
has infinitesimal weights $\pm m/2$ and determinant
$\mathrm{sgn}^{m+1}$. Here $m$ is odd in both pairs.
Each of these summands is symplectic,
and the pair admits no invariant nondegenerate
symmetric form. Use the sign alternative and local
factorization in \cite[\S2.5, Theorem~2.6.1]{GeT}.
This gives a simple generic global parameter for
$\mathrm{SO}_5$.

By \cite[Theorem~4.0.1 and Remark~4.0.2]{Tai}, the
packet contributes on $A$. Indeed the global component
group modulo the dual centre is trivial by simplicity.
The real parameters are discrete with integral regular
infinitesimal character for $A$, so each gives the
finite-dimensional representation on the compact
form. At finite places we may use the split packets.
We use the standard four-dimensional representation
of the dual group $\mathrm{Sp}_4$ for the Hecke
polynomials, with the normalization
$|\det|^{-3/2}$ after transfer to $\GL_4$.

\subsection{A local compact type}
For (1) use $J=\mathrm{SO}_5(\Z_p)$ in the split
model and its trivial representation $\tau$. For (2)
use the given parameter with trivial Deligne $\SL_2$.
For the particular choice at $\Q_3$ take a bounded
parameter with inertia $\TT$, trivial Deligne $\SL_2$ and Frobenius
cycling the four lines with fourth power $-1$. To see
it directly, start with the successive translates
$e_j=\Phi^je_0$, $0\le j<4$, with $\Phi e_3=-e_0$.
Let the tame generator have eigenvalues
$\zeta^{3^{-j}}$ for a primitive fifth root $\zeta$,
with exponents taken modulo five. Set
$\langle e_0,e_2\rangle=\langle e_1,e_3\rangle=1$
and complete by alternation with the other pairs
zero. This gives the tame relation and the asserted
pairing. The Weil representation is irreducible.

For any parameter in (2) the corresponding split
$\mathrm{SO}_5(\Q_p)$ packet has one member $\pi_*$,
which is supercuspidal.
Indeed use the trivial-central-character case of
\cite[Main Theorem and \S6]{GaT} and the agreement
with the tempered packets of Arthur
\cite[Theorems~2.6.1 and~2.8.1]{GeT}. The centralizer
modulo the centre is trivial. The non-supercuspidal
parameters in the description of \cite[\S6]{GaT}
cannot have irreducible Weil representation.
By \cite[Theorem~7.14]{Ste}, applicable in odd residue
characteristic, choose a compact open subgroup $J$
and a smooth irreducible $\tau$ such that
\[
          \pi_*\simeq
          \mathrm{c\text{-}Ind}_{J}^{\mathrm{SO}_5(\Q_p)}
                      \tau .
\]
Thus any irreducible smooth representation containing
$\tau$ is $\pi_*$ by Frobenius reciprocity. This
argument imposes no genericity condition on a
reduction of the tame characters.

\subsection{Algebraic coefficients and congruence}
Use $J$ at $v_0$. Keep the initial algebraic weights at
the other embeddings. At the other finite places,
including the remaining places over $p$, choose
a level supporting the initial representation.
Shrink at one additional place away from $p$ to
make every stabilizer trivial. Indeed the stabilizers
are finite by compactness at infinity and a sufficiently
small principal congruence subgroup at the additional place
is torsion-free.

With the convention $f(xj)=j^{-1}f(x)$, use the dual
of a smooth $J$-type together with algebraic coefficients
for the compact real weights, transported to the $p$-adic
places. These are algebraic modular forms as in
\cite[\S4]{EL} with trivial central character.
Fix lattices in the unchanged algebraic coefficients.
These spaces have the exactness property of
\S\ref{reduction:coeff}. The initial local member restricted
to $J$ contains a smooth irreducible representation.
Choose stable lattices in its dual and in the initial
algebraic factor at $v_0$. Use as $\mathbb T$ all
coefficients of the normalized standard Hecke polynomials
away from the level, $p$ and the ramified primes.
These operators are integral at $p$ by the Satake
formulas, since the normalizing powers of the residue
norm are units. Lemma~\ref{reduction:constituent} gives a
simple constituent $\sigma$ of the reduced coefficient
at $v_0$ on which the residual system occurs in the
space of forms.

The next lemma bounds the weight needed to recover
$\sigma$ after imposing the new smooth type. The key
point is that two traces detect the characteristic
polynomial in the standard orthogonal representation.

\begin{lem}\label{reduction:twotraces}
Let $J\subset\mathrm{SO}_5(\Q_p)$ be compact. Given a
nonzero finite-dimensional smooth representation $T$
of $J$ in characteristic zero and a smooth simple
representation $\sigma$ in characteristic $p$, there
is an irreducible algebraic representation $W$ of
$\mathrm{SO}_5$ of highest weight $(a,b)$ with
\[
           a\le 2(p-1),\qquad a+b\le 3(p-1)
\]
such that $\sigma$ occurs in the reduction of
$W\otimes T$.
\end{lem}
\begin{proof}
Take a $J$-stable $\Z_p$-lattice in the standard
five-dimensional representation $U$. Write
$\Gamma\subset\SL_5(\F_p)$ for the image on its
reduction. The kernel is pro-$p$, hence acts
trivially on every smooth simple module in
characteristic $p$. Work over splitting fields.

For a $p$-regular element of $\Gamma$, let $x,y$
be the Brauer character values of $\bar U$ and
$\bigwedge^2\bar U$. They are the first two
elementary symmetric functions of the Teichm\"uller
lifts of the five eigenvalues. The characteristic
polynomial on $\bar U$ is
\[
            Z^5-\bar x Z^4+\bar y Z^3-\bar y Z^2
                         +\bar x Z-1 ,
\]
since the eigenvalues occur with their inverses,
an identity inherited from the orthogonal group.
In particular $(\bar x,\bar y)\in\F_p^2$ determines
$(x,y)$. Among $p$-regular elements the pair for the
identity occurs only there, since such elements are
semisimple and $\Gamma$ acts faithfully.

On the set of distinct pairs $(x,y)$ the monomials
$x^i y^j$ with $0\le i,j\le p-1$ span all functions
in characteristic zero. Indeed $\Gamma\subset\SL_5(\F_p)$,
so the reduced pairs $(\bar x,\bar y)$ lie in $\F_p^2$, and distinct
pairs have distinct reductions. Every function on $\F_p^2$ is a
polynomial of degree at most $p-1$ in each variable, so the evaluation
matrix has full row rank even after reduction. Thus the Brauer character of the regular
module, supported at the identity, is a linear
combination of the characters of
\[
             \bar U^{\otimes i}\otimes
                  (\textstyle\bigwedge^2\bar U)^{\otimes j}.
\]
Tensor with a simple factor of $\bar T$. The regular
module tensored with any nonzero module is free for
the diagonal action. Independence of irreducible
Brauer characters therefore shows that $\sigma$
occurs in at least one of the displayed modules
tensored with $\bar T$. For this independence one can
also reduce a putative relation with a unit coefficient.
The resulting relation between ordinary matrix traces
in characteristic $p$ holds on every element, since
its trace equals that of its $p$-regular part. This
contradicts the independence of the traces on the
simple factors of the split semisimple quotient of
the group algebra.

Decompose $U^{\otimes i}\otimes(\bigwedge^2 U)^{\otimes j}$
in characteristic zero and use independence of
semisimplified reduction from the lattice. Some
irreducible summand $W$ works. In the standard
coordinates the weights of $U$ are $0,\pm e_1,\pm e_2$, and the weights of $\bigwedge^2 U$
are sums of two distinct ones. Hence $a\le i+j$ and
$a+b\le i+2j$, giving the bounds.
\end{proof}

Take $T=\tau^\vee$ in Lemma~\ref{reduction:twotraces}.
Apply Lemma~\ref{reduction:constituent} with this choice
of $W\otimes\tau^\vee$. We obtain an automorphic
representation on $A$ with the same residual
polynomials and the specified $J$-type at $v_0$. All weight
choices here are on the adjoint
group, so the central character stays trivial.

\subsection{Returning to a local symplectic lift}
\begin{proof}[Conclusion of the proof of Proposition~\ref{reduction:local3}]
We show that the global parameter of the new form is
simple generic. This is where residual irreducibility
enters the transfer back to $\GL_4$. By
\cite[Theorem~4.0.1]{Tai}, write this parameter as
$\boxplus_i\Pi_i[d_i]$
with $\Pi_i$ self-dual cuspidal of degree $n_i$
and $\sum_i n_i d_i=4$. Its standard infinitesimal
character at each real place consists of two opposite
pairs of distinct elements of $\tfrac12+\Z$. In
the usual coordinates for $\mathrm{SO}_5$, a dominant
weight $(a,b)$ with $a\ge b\ge0$ gives positives
$a+3/2,b+1/2$. For each of the $d_i$ exponents
\[
             j=(d_i-1)/2,\ (d_i-3)/2,\ldots,(1-d_i)/2
\]
the twists $\Pi_i|\det|^{j+(n_i-4)/2}$ are regular
algebraic, since their infinitesimal weights are
distinct and in $(n_i-1)/2+\Z$. They are polarized
cuspidal, with the polarizing norm power trivial on
the real signs. By \cite[Theorem~2.1.1]{BLGGT} they have
Galois representations. Taking their direct sum
gives exactly the normalized polynomials outside
the bad places, since
$j+(n_i-4)/2+(1-n_i)/2=j-3/2$.
The reduction is absolutely irreducible by Chebotarev,
Brauer--Nesbitt and the choice of the Hecke ideal.
Thus there is just one term and $d_i=1$.

The transfer $\Pi'$ is consequently a self-dual
regular algebraic cuspidal representation of
$\GL_4(\mathbb A_E)$. The corresponding
Galois representation is regular de Rham and symplectic
of multiplier $\eps_p^{-3}$ by \cite[Theorem~2.1.1]{BLGGT}.
The stated weights follow from the infinitesimal
character just given, shifting by $3/2$ and negating
in our convention.

In (1) the transfer at $v_0$ is unramified by spherical
transfer, hence the lift is crystalline by the same theorem.
In (2) the member at $v_0$ is $\pi_*$. Its Langlands
parameter is the given irreducible parameter. Indeed a
non-tempered Langlands packet consists of parabolically
induced Langlands quotients and cannot contain $\pi_*$.
For the tempered correspondence use
\cite[Theorems~2.6.1 and~2.8.1]{GeT}. Now
\cite[Theorem~A]{BLGGT-LG} gives the required semisimplified
Weil representation up to the normalizing unramified
twist. Monodromy vanishes, since its kernel is nonzero
and Weil-stable. The lift is potentially crystalline.

Scale the alternating form on a stable lattice to
give nonzero reduction. The reduction is perfect
by absolute irreducibility over $E$. The prescribed
residual identification on $G_E$ takes this form
to a scalar multiple of the old one by Schur's
lemma. Adjust by a scalar after extending coefficients
and lift the resulting symplectic change of basis.
Restriction at $v_0$ now gives a lift of the actual
local representation over $\Q_p$. This proves the proposition.
\end{proof}

\section{Global symplectic deformations}\label{reduction:lifting}
The prescribed components enter two deformation problems.
The symplectic problem over $\Q$ has a dimension lower
bound. A unitary problem over a CM field gives finiteness.
The link is a lift $W$ already available before we
specify the new components. Its potential automorphy
supplies the automorphic hypothesis in
\cite[Theorem~5.2.1]{BG}, even when its local types differ
from all those we wish to prescribe.

\begin{prop}[Change of components]\label{reduction:global}
Let $\ell$ be odd and $\mu=\eps_\ell^{-3}$. Suppose
$W:G_\Q\to\GSp_4(\bQ_\ell)$ is finitely ramified, of
multiplier $\mu$, regular and potentially crystalline
at $\ell$, with adequate residual image on $G_{\Q(\zeta_\ell)}$.
Write $\bar V$ for its reduction. Let $S$ contain $\ell$
and all primes of ramification of $W$. At each prime of
$S$ choose a nonempty geometric component of the framed
symplectic lifting ring of $\bar V$ with $\ell$ inverted,
multiplier $\mu$, fixed inertial type and zero monodromy.
At $\ell$ also prescribe regular Hodge type.
\begin{enumerate}
\item There is a symplectic lift on these components,
unramified elsewhere. It is potentially automorphic
over a totally real Galois extension and belongs to
a strictly pure compatible system with the corresponding
self-duality.
\item Automorphy of any such lift implies automorphy of
$W$, with no requirement that $W$ lie on the chosen
components.
\end{enumerate}
\end{prop}

\begin{proof}
All occurrences of potential diagonalizability here are
for the standard representation. By \cite[Theorem~1.1]{DF}
it holds for $W$ and for every point of the prescribed
regular potentially crystalline component at $\ell$.

\paragraph{The dimension bound.}
The unframed fixed-similitude global deformation ring
$R$ on the prescribed symplectic components has
dimension at least one, by \cite[Proposition~4.2.6]{BG}.
The derived Lie algebra $\mathfrak{sp}_4$ has dimension
ten and nondegenerate trace pairing. Its invariants
on $G_{\Q(\zeta_\ell)}$ vanish by Schur's lemma,
since a scalar in this Lie algebra is zero.
This also gives the dual twist vanishing there.
The full Lie algebra invariants are the centre.
The two eigenspaces of complex conjugation are paired
Lagrangians, giving dimension four for the derived
Lie algebra invariants at infinity, the dimension
of the flag variety. The abelianization is the multiplier.
For the local dimensions with zero monodromy at every finite
place use \cite[Theorem~3.3.8]{BG} in the same dimension
calculation. Distinct Hodge--Tate weights give regular
Hodge type.

\paragraph{The unitary problem.}
Apply Lemma~\ref{reduction:potential} to $W$, obtaining a totally
real Galois field $E$ disjoint from
$D_0=\Q^{\ker\bar V}(\zeta_\ell)$. The normalization
$\mu=\eps_\ell^{-3}$ gives the trivial automorphic polarizing
character throughout the argument.
Choose an imaginary quadratic field $J$ split at $S$
and disjoint from $ED_0$. Choose a real quadratic
field $M$ with the same local square classes as $J$
at the primes ramified in $J$ and with a fresh ramified
prime outside $EJD_0$. Put $F^+=EM$, $F=EJM$.
Thus $F/\Q$ is Galois, $F$ is disjoint from $D_0$,
and $F/F^+$ is CM, unramified at all finite places
and split above $S$. Indeed the ramified local fields
of $J$ are already contained in the corresponding
completions of $M$. Use the unitary polarized problem
over $F/F^+$ associated to the restriction of the
symplectic representation as in \cite[\S1.1]{BLGGT}.
Its multiplier is $\mu|_{G_{F^+}}$.
The cyclotomic residual image on $G_{F(\zeta_\ell)}$
is unchanged and $\zeta_\ell\notin F$. By soluble base
change $W$ gives a potentially diagonalizable automorphic
lift there.
It stays irreducible by the residual condition and is
unramified away from $S$ also on the automorphic
side by local--global compatibility. The polarization
agrees on reduction by construction.

At each chosen split place take a framed $\GL_4$
component containing the image under restriction of
the specified symplectic component. Fix the restricted
inertial type and zero monodromy and, at $\ell$, the
restricted Hodge type. Such a component exists by
irreducibility of the image. It is a component also
of the corresponding problem allowing monodromy
\cite[paragraph before Theorem~3.3.8]{BG}.
The maps on reduced flat closures follow by
saturation. At $\ell$ the restricted representation is regular
potentially crystalline, so \cite[Theorem~1.1]{DF} applies
over the new completion as well.

Apply \cite[Theorem~5.2.1]{BG} with both CM fields
equal to $F$ and the infinite places added to the
set of places above $S$. That theorem holds for every odd
$\ell$ not dividing the rank under the adequacy hypothesis. Its
hypotheses are verified in Remark~\ref{small:BG}. At a split finite place
the polarized local condition is exactly the framed
condition at the chosen place. The discrete series
and oddness assumption is $\mu(c)=-1$ at each real
place by \cite[\S5.1]{BG}. We have $\ell\nmid4$,
the same adequate image on cyclotomic restriction and
the potentially diagonalizable automorphic lift $W$ of
the specified multiplier. We use the finiteness statement
proved in the course of \cite[proof of Theorem~5.2.1]{BG}.
The universal fixed-multiplier unitary ring $R_U$ on
these components is finite over the coefficient integers.
More precisely, the proof first obtains an automorphic
point on these components and then applies
\cite[Theorem~2.3.2]{BLGGT}. This is why the initial
automorphic point may have other local types.

\paragraph{Restriction and existence.}
Restriction and polarization induce a surjection
$R_U\to R$. To see this, write $k$ for the common
residue field and $\mathfrak s=\mathfrak{sp}_4(k)$
with action through $\bar V$. The composite on tangent
spaces with the map forgetting polarization over $F$
is the restriction of
\[
  H^1(G_\Q,\mathfrak s)
    \longrightarrow H^1(G_F,\mathfrak s)
    \longrightarrow H^1(G_F,\operatorname{End}_k(\bar V)).
\]
Indeed fixed-multiplier infinitesimal lifts give
$\mathfrak s$-valued cocycles. Infinitesimal conjugation
by a similitude gives a coboundary in $\mathfrak s$,
since the scalar part acts trivially and $\ell$ is odd.
The first arrow is injective by inflation--restriction,
as $F/\Q$ is Galois and $\mathfrak s^{G_F}=0$ by
absolute irreducibility. The second is split injective
because $X\mapsto (X-X^*)/2$, with $*$ the symplectic
adjoint, is an equivariant projection. Thus the
relative cotangent map from $R_U$ to $R$ over the
coefficient integers is surjective. Completeness and
Nakayama's lemma give the asserted ring surjection.

Consequently $R$ is finite over the coefficient
integers. Its dimension is at least one, so it has a
characteristic-zero point on the prescribed components.

\paragraph{The compatible system.}
Apply Lemma~\ref{reduction:potential} to the resulting lift,
avoiding the component field and the residual field
with $\zeta_\ell$ adjoined. Its restriction stays absolutely
irreducible by the residual condition. Lemma~\ref{reduction:compat}
now gives the system, with the prescribed types and zero
monodromy also at matching coefficient primes. In
particular at a good prime the matching member is
crystalline. Self-duality and determinant are preserved
by comparison of good polynomials.

\paragraph{The return implication.}
Take an imaginary quadratic field split at $\ell$ and disjoint
from $D_0$. The cyclotomic residual image is unchanged,
and residual irreducibility ensures cuspidality after
base change. If the new lift is automorphic, it gives
a potentially diagonalizable witness there by the
observation following Lemma~\ref{reduction:potential}. Apply
\cite[Theorem~1]{DG} to $W$ and descend by
\cite[Lemma~2.2.2]{BLGGT}.
\end{proof}

\begin{rem}
The fixed normalization does not limit the lifting argument.
For odd powers $\eps_\ell^a$ and $\eps_\ell^w$ with the same
residual multiplier, $\ell-1$ divides $w-a$. The character
\[
           \gamma=(\eps_\ell[\bar\eps_\ell]^{-1})^{(w-a)/2}
\]
is trivial on reduction and has square $\eps_\ell^{w-a}$.
Here brackets denote the Teichm\"uller lift. Twist the
initial point by $\gamma$, then twist the entire problem
by $\eps_\ell^{(-3-w)/2}$. This reduces existence to
Proposition~\ref{reduction:global}. Undo the common twist and,
for the implication on automorphy, the first twist as
well. Both characters are algebraic and unramified away
from $\ell$.
\end{rem}

If any member in use is automorphic with the indicated
polarization, equality of good polynomials gives
automorphy of the others. We verify irreducibility and
the sign of the pairing for the members at which we
apply the proposition again.

\section{Irreducibility and adequacy}\label{reduction:adq}
\subsection{A four-cycle on inertia lines}

Let $W$ be a member of a system obtained from a symplectic lift of multiplier
$\eps_\ell^w$, $w$ odd, and type $\TT$ at three.
For $\ell\ne3,5$ both $W$ and its residue are absolutely
irreducible just on the decomposition group at three.
Indeed Frobenius permutes the four distinct inertia
characters transitively. The characteristic-zero
duality
\[
           W^\vee\otimes\eps_\ell^w\simeq W,
           \qquad\det W=\eps_\ell^{2w}
\]
holds at every such coefficient place by comparison
of good polynomials with the original symplectic lift.
The pairing is alternating. To see the sign, take
a nonzero vector $v$ on one inertia line and write
$\Phi$ for Frobenius. The lines of $v,\Phi^2v$ pair
perfectly, and $\Phi^4v=-3^{2w}v$ by the determinant
of the four-cycle. Applying $\Phi^2$ to the pair gives
$\langle\Phi^2v,v\rangle=-\langle v,\Phi^2v\rangle$.
By irreducibility this gives the claimed sign.
Scale the form on any stable lattice to be integral
with nonzero reduction. Its radical modulo the maximal
ideal is invariant, so the resulting form is perfect.

\begin{lem}\label{reduction:schur}
Let $\ell$ be odd, $r\ne \ell$ a prime, and $U$ an absolutely
irreducible four-dimensional representation of $G_\Q$
over $\bF_\ell$. Its restriction to $G_{\Q(\zeta_\ell)}$
is absolutely irreducible in either of the following cases.
\begin{enumerate}
\item The restriction to $G_{\Q_r}$ is absolutely
irreducible and $(r/\ell)=1$.
\item There is a multiplicity-one inertia character at $r$
whose line is Frobenius stable, and $(r/\ell)=-1$.
\end{enumerate}
\end{lem}
\begin{proof}
If restriction to $G_{\Q(\zeta_\ell)}$ were reducible,
there would be a quadratic cyclotomic self-twist.
Indeed restriction to this normal subgroup is semisimple
and the dimension of its endomorphisms is the sum
of the intertwining dimensions for twists by the
characters of the cyclic quotient. In formulas, with
$\Gamma=\Gal(\Q(\zeta_\ell)/\Q)$ of order prime to $\ell$,
\[
   \End_{G_{\Q(\zeta_\ell)}}(U)=\bigoplus_{\chi\in\widehat\Gamma}
                 \Hom_{G_\Q}(U,U\otimes\chi),
\]
and the summand for $\chi=1$ consists of the scalars. A nontrivial
self-twist has order dividing four by the determinant,
and a power of it has order two.

The quadratic character is unramified at $r$ and its
value on Frobenius is $(r/\ell)$. In (1) an intertwiner
therefore commutes with the entire decomposition group.
By Schur's lemma it is scalar, which is impossible for
an isomorphism to a nontrivial twist. In (2) it must
preserve the specified inertia line, where the twist
negates the nonzero Frobenius eigenvalue.
\end{proof}

\subsection{A uniform adequacy criterion}

\begin{lem}\label{reduction:smalladequate}
Let $p\ge5$ and let $H\subset\mathrm{Sp}_4(\bF_p)$ be
finite and absolutely irreducible. If $p=5$ or $7$,
suppose in addition that $H$ contains an element $z$
of prime order $N>5040$ with an eigenvalue of multiplicity
one. Then $H$ is adequate.
\end{lem}
\begin{proof}
Put $A=H^+$, the normal subgroup generated by the
$p$-elements. By Clifford theory the restriction to
$A$ is a sum of simple representations of common
dimension $d\mid4$. Since $d<p$, we may apply
\cite[Theorem~1.3 and Corollary~1.4]{GHT}. For $p\ge11$
none of the exceptions has $d\in\{1,2,4\}$. For the
remaining primes we explain how the simple eigenvalue
and the symplectic form exclude every exception.

Suppose first that the image of $A$ on one simple
constituent has order at most $5040$ and $d>1$. This
holds for the following entries of the list.
\[
\begin{array}{ccl}
 \toprule
 p&d&\text{Image on a constituent}\\
 \midrule
 5&2&\PSL_2(\F_5),\ \SL_2(\F_5)\\
 5&4&\SL_2(\F_9)\\
 7&4&\PSL_2(\F_7),\ \SL_2(\F_7),\ 2.A_7\\
 \bottomrule
\end{array}
\]
All constituent images are conjugate up to an
automorphism of $A$. Conjugation by $z$ fixes their
kernels, since it permutes at most four of them. On
each quotient it acts trivially, as a permutation of
at most $5040$ elements of order dividing $N$.
The kernels intersect trivially, so $z$ centralizes
$A$. Its simple eigenline would then be an $A$-line,
contrary to $d>1$.

The tensor product exception for $p=5$ and $d=4$
has $A$ a central quotient of
$\SL_2(\F_5)\times\SL_2(\F_{5^a})$, acting by two
two-dimensional factors. Each factor preserves an
alternating form, since its determinant is trivial by
perfectness. Their tensor product is a nondegenerate
symmetric form. By absolute irreducibility on $A$ and
Schur's lemma this is incompatible with the given
alternating form in odd characteristic.

There remains the soluble exception with $A$
irreducible. Every normal subgroup of $A$ acts
homogeneously. Its isotypic summands are permuted
by $A$ and the $5$-elements act trivially on a
set of at most four elements. In particular every
abelian normal subgroup is scalar. Let $Z$ be the
scalar subgroup of $A$. As $A/Z$ is nontrivial
and soluble, it has a nontrivial characteristic
abelian subgroup, for example its last nontrivial
derived group. Let $B$ be the inverse image of
this subgroup in $A$. Then $B$ is normal in $H$,
$[B,B]\subset Z$, and the centre of $B$ is precisely
$Z$ since it is abelian and normal in $A$.
Consequently the matrices for representatives of
$B/Z$ have distinct characters under conjugation by
$B$, given by the scalar commutators. They are
linearly independent, so $|B/Z|\le16$. Thus
$|B|\le32$, since $Z\subset\{1,-1\}$. Now $z$
centralizes $B$. The homogeneous $B$-action cannot
have a one-dimensional constituent, since $B$ is
not scalar. This gives the last contradiction.
\end{proof}

\section{Reduction to ramification at two and three}\label{reduction:last}

\begin{proof}[Proof of Theorem~\ref{reduction:main}]
Start with $V_3$ of Section~\ref{reduction:aux} and its residue $\bV$.
Let $P$ consist of all primes other than two and
three dividing the discriminant of $K$ or below the
conductor of $r$. It contains $u,t$. All primes in $P$
are at least five. The system has finite inertia at $P$
and is good away from $P\cup\{2,3\}$. At three the $3$-adic member is
potentially crystalline, even when three ramifies in
$K$, by restriction to the inducing field. Its
cyclotomic residual image is adequate by
Lemma~\ref{reduction:adequate3}.

The following table explains the order in which the
ramification will be removed. In the first congruence
in dimension four we impose types at three and at a
new prime $q$. The types at $u$ and $t$ come from
\eqref{reduction:route}.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Prime & Inertia and Frobenius & Use in the argument\\
\midrule
$3$ & order five, one four-cycle & irreducibility away from $3,5$\\
$u$ & order $h$, one four-cycle & irreducibility at $5$\\
$t$ & order $N$, a two-dimensional fixed space & adequacy at $5,7$\\
$q$ & order nine, four stable lines & cyclotomic restriction at $p\in P$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{An auxiliary prime and the change at three.}
Fix an order for removing $P$ with five first if present
and $t$ last.
Choose a prime $q$ outside $P\cup\{2,3,5,7,h,N\}$
such that
\[
 q\equiv1\bmod36,\qquad
 \left(\frac{q}{p}\right)=-1\quad(p\in P),
\]
with $\bV(\Frob_q)$ semisimple. Indeed prescribe
these cyclotomic conditions in
$\Q(\zeta_{36},(\zeta_p)_{p\in P})$, then lift to the
compositum with the residual kernel field. Raise the
element to a sufficiently large power of three to kill
the $3$-part of its order. Its action on $\zeta_{36}$
and the quadratic conditions are unchanged.
Apply Chebotarev to the resulting conjugacy class.
Since $q\equiv1\bmod36$, the residual multiplier
$\bar\eps_3^{-3}$ is trivial on $\Frob_q$, the tame characters of order
nine at $q$ are fixed by Frobenius, and $(3/q)=1$.

Since the residual multiplier on this Frobenius is one,
there is a symplectic eigenbasis after extension of
coefficients. In the two hyperbolic planes take inertia
characters
\[
          \alpha,\alpha^{-1}\quad\text{and}\quad
          \alpha^2,\alpha^{-2}
\]
for a tame character $\alpha$ of order nine at $q$.
Use diagonal lifts of the Frobenius eigenvalues with
product $q^{-3}$ on each plane. They commute with
inertia and $q\equiv1\bmod9$, so this is a local
lift of the actual unramified residue with prescribed
multiplier.

In every use of Proposition~\ref{reduction:global} take $S$
to include the coefficient prime and the union
of the old and new conductor supports. The current
member is the old lift $W$. At three take the
local lift of Proposition~\ref{reduction:local3}(2),
at $q$ the point just constructed, and at $P$ the
old points. At two keep
the old point in all cases. Although the induction
may have a ramified quadratic self-twist there,
the final lifting criterion permits this. The
three-adic source is
regular potentially crystalline, so Proposition~\ref{reduction:global}
with the unchanged multiplier $\eps_3^{-3}$ gives another
nonautomorphic system, now with type $\TT$ at three
and the four specified inertia characters at $q$.

\paragraph{Eliminating $P$.}
At each $p$ in turn take the $p$-adic member of the
current system. For $p\ne5$ its polarized residue
is absolutely irreducible by $\TT$. If $p=5$ this
follows instead from the inertia at $u$ with
its four characters of order $h$ and the four-cycle
of Frobenius. The same calculation with this
four-cycle gives the alternating perfect integral
pairing.

At $q$ the four inertia characters of order
nine remain distinct modulo $p$ and each line is
Frobenius stable. Since $(q/p)=-1$, Lemma~\ref{reduction:schur}(2)
gives absolute irreducibility on $G_{\Q(\zeta_p)}$.
Apply Lemma~\ref{reduction:smalladequate} to the image on this
subgroup, where the multiplier is one. For $p=5,7$
the additional hypothesis holds because inertia at
$t$ still has eigenvalues $1,1,\zeta_N,\zeta_N^{-1}$.
Indeed $t\ne p$ and $t$ has not yet been removed.

Keep multiplier $\eps_p^{-3}$. Use
Proposition~\ref{reduction:local3}(1) for a regular crystalline
lift at $p$. Its hypothesis on the old member holds
by compatibility, since that member is potentially
crystalline. Keep the old local points at the other
bad primes. Proposition~\ref{reduction:global} gives another
nonautomorphic system, now good at $p$, preserving
the four characters at $q$, the type at two and
the type $\TT$ at three.

\paragraph{Eliminating $q$.}
At the final prime $q$ we again have absolute
irreducibility on the decomposition group at three
by $\TT$. This time $(3/q)=1$ since $q\equiv1\bmod12$.
Lemma~\ref{reduction:schur}(1) gives absolute irreducibility
on $G_{\Q(\zeta_q)}$, hence adequacy by
Lemma~\ref{reduction:smalladequate} since $q\ge11$. No uniform bound on
weights is required. Repeat the crystalline replacement
at $q$, preserving the places at two and three.
The new nonautomorphic system is good outside two
and three, of multiplier $\eps^{-3}$,
with type $\TT$ at three and finite inertial type
with zero monodromy at two.

Its dyadic member $Y$ is absolutely irreducible,
with an alternating pairing by the order-five
argument. It is potentially automorphic over a totally real Galois
field by Proposition~\ref{reduction:global}(1). The remaining conditions
defining $\mathcal Y$ hold by Lemma~\ref{reduction:compat}(2): the
common Weil--Deligne parameter at two has finite inertia and zero
monodromy, so $Y$ is potentially crystalline at two, and the labelled
weights are those of the system, which are distinct. Automorphy would give automorphy back
at $q$ by compatibility. This proves the theorem.
\end{proof}

\section{The residual representation over the rationals}\label{comparison:residual}
We turn to Theorem~\ref{comparison:target}. Put $k=\overline{\F}_2$.
The characters of $\TT$ will be regarded as taking values
in $k^\times$ or as their Teichm\"uller lifts. At three
we prescribe the inertia representation itself in both
characteristics. Our first goal is to identify the
residual field. The character of order five gives a
lower bound on the degree. To obtain an upper bound
we use the action of a dyadic decomposition group on a
symplectic four-space.

\begin{thm}\label{comparison:unique}
Up to conjugacy there is exactly one representation
\[
                 \br:G_\Q\longrightarrow\Sp_4(k)
\]
unramified away from two and three and of type $\TT$ at three.
It is absolutely irreducible. Put $J=\Q(\sqrt{-2-\sqrt2})$.
The representation is induced from any order-five ray character
of $J$ of modulus $(3)$, and has image $C_5\rtimes C_4$ with
faithful action. The decomposition group at two equals
the inertia group and is cyclic of order four, acting by a
single Jordan block.
\end{thm}

\subsection{Local ramification at two}

We now begin the proof of Theorem~\ref{comparison:unique}. Let $L$ be the field of $\br$, $G=\Gal(L/\Q)$, $n=|G|$,
$v=v_2(n)$. In the residual calculation let $D,I,P$ denote decomposition, inertia and wild
inertia at two. Put $\delta=v_2(d_L)/n$ for the exponent in
the root discriminant. Thus
\begin{equation}\label{comparison:rd}
                      \rd(L)=2^\delta 3^{4/5}.
\end{equation}
At three Frobenius permutes the four distinct lines in a cycle,
since $3$ has order four modulo five. This proves absolute
irreducibility already locally and implies $20\mid n$.

\begin{lem}\label{comparison:elementary}
Suppose an elementary abelian $2$-extension $B/A$ of dyadic local
fields is totally ramified of degree $N$ and the absolute
ramification index of $A$ is $e$. Its contribution to the
normalized discriminant exponent is at most
\[
            \frac{v_A(\mathfrak d_{B/A})}{eN}
                        \le 2+\frac1{2e}-\frac2N
\]
where $\mathfrak d_{B/A}$ is the relative discriminant ideal.
If the associated Kummer classes all have even valuation the
term $1/(2e)$ can be omitted.
\end{lem}
\begin{proof}
A quadratic character coming from a unit has conductor exponent
at most $2e$, by the discriminant of the polynomial $X^2-u$.
For odd valuation the bound is $2e+1$. At most half the classes
have odd valuation, and the trivial character contributes zero.
The conductor--discriminant formula gives the assertion.
These normalized contributions add in towers.
\end{proof}

\begin{lem}\label{comparison:central}
Let $A$ be a finite unramified extension of $\Q_2$ and
$M/A$ a totally ramified Galois extension of degree $2^r$.
Suppose its group $P$ has an elementary abelian central
subgroup $Z$ with elementary abelian quotient $C=P/Z$ of
rank $m$. Put $W=C^\vee\subset A^\times/A^{\times2}$ by
Kummer theory, with duals over $\F_2$. Let $\omega\in C$
be valuation modulo two on $W$. For upper numbering we have
\[
 |P^{2+}|\le 2^{\min(m,r-m)},\qquad
 |P^{(5/2)+}|\le2,\qquad P^{3+}=1.
\]
If a lift of $\omega$ to $P$ has square one, then
$P^{(5/2)+}=1$.
\end{lem}

\begin{proof}
Write $W_0$ for the unit subspace. For $\eta\in Z^\vee$
let $q_\eta$ be the pushout of the central extension class in
$H^2(C,\F_2)=\Sym^2 W$. As a quadratic form on $C$ its
value at $z$ is $\eta(\tilde z^2)$, by restriction to the
cyclic subgroup generated by $z$. The map $\eta\mapsto q_\eta$
is linear.

Replace $A$ by its unramified quadratic extension and $M$
by the compositum. The group, its ramification filtration
and the Kummer valuations are unchanged, by total
ramification and compatibility with unramified base change.
All products of two classes in $W$ now vanish under
inflation to $H^2(G_A,\F_2)$, with $A$ denoting the
enlarged field. Indeed restriction multiplies the local
Brauer invariant by two. Choose a basis of $W_0$ and,
if necessary, complete it by one class of odd valuation.
We can thus treat the monomials of $q_\eta$ separately.

For a basis monomial $xy$ take a continuous cochain
$b:G_A\to\F_2$ with
\[
       b(gh)=b(g)+b(h)+x(g)y(h).
\]
It exists by the vanishing of the cup product. We claim
that the extension cut out by the triple $(x,y,b)$
has last upper break at most $2$, $5/2$ or $3$ according
as zero, one or two of the factors have odd valuation.
If $x=y$ the triple gives a cyclic quartic extension.
Its order-four character has square $x$, of conductor
exponent at most two for a unit and at most three otherwise.
Use local reciprocity and
$(1+2^j\mathcal O_A)^2=1+2^{j+1}\mathcal O_A$ for $j\ge2$
to obtain the claim.

For independent factors the triple gives a dihedral extension
of order eight. Indeed the triples form the upper unitriangular
group in dimension three over $\F_2$, and the image maps
onto its abelianization, so contains the commutator subgroup. Choose the order of the two factors so $y$ is a unit.
This is possible since only one basis element has odd
valuation. Put $B=A(\sqrt y)$, using the same letters for
square classes and characters. It is ramified since it
lies in $M$, hence has upper break one. On $G_B$ the cochain $b$ is a character
with Kummer class $a$. The cochain identity shows that its
conjugate differs by $x|_{G_B}$. Thus $N_{B/A}a$ represents
$x$ or $xy$ modulo squares in $A$, since the kernel on square
classes from $A$ to $B$ is generated by $y$. If both factors are units,
$v_B(a)=v_A(N_{B/A}a)$ is even. In this case the characters
$b|_{G_B}$ and $x|_{G_B}$ have upper break at most three,
by the discriminant of a square root of a unit and $e_B=2$.
In general they have break at most four. If $s$ is the stated
bound over $B$, Herbrand's theorem gives the bound
$1+(s-1)/2$ over $A$, as claimed.

To pass back to $\eta$, choose a section of $P\to C$
sending zero to the identity. Apply $\eta$ to the central
coordinate of $G_A\to P$ in this section. The coboundary
of this cochain is the inflation of a cocycle representing
$q_\eta$. If $q_\eta=\sum_i x_i y_i$ as above, it therefore
differs from the sum of the corresponding $b_i$ by a
cochain inflated from $C$ and a quadratic character of $A$.
Here the inflated cochain is normalized. The last two
terms vanish on $G_A^{2+}$, which already maps into $Z$.
Compatibility of upper numbering with quotients now shows
that $\eta$ kills the ramification group beyond the bound
appropriate to $q_\eta$.

Finally $\Sym^2 W_0$ has codimension at most $m$ in
$\Sym^2 W$, while $W W_0$ is the kernel of evaluation at
$\omega$, of codimension at most one. Since $|Z|=2^{r-m}$,
this proves all assertions.
\end{proof}

\begin{lem}\label{comparison:bound}
Put $\eta=1$ if $D=I$ is a Sylow $2$-subgroup of $G$
and $\eta=0$ otherwise. Then
\begin{equation}\label{comparison:uniform}
                \delta\le\frac{29}{8}-\frac{6-3\eta}{2^v}.
\end{equation}
\end{lem}
\begin{proof}
Write $|P|=2^r$ and $t=|I/P|$. Recall $2\le v$ and
$r\le v$. If $P=1$ then $\delta<1$. Otherwise a simple
$D$-module has trivial $P$-action, since invariants
under a normal $2$-group are nonzero. The given
symplectic module is therefore not semisimple. It has
a simple isotropic submodule. Indeed split off
nondegenerate simple submodules by orthogonal complements
until such a submodule occurs. Filter by this submodule
and its perpendicular.

If the submodule is a plane, or if it is a line and
the middle two-space is semisimple, then $P$ is
elementary abelian. In the first case $P$ embeds in the
additive radical of the Siegel parabolic. In the second,
the radical in blocks $1,2,1$ has coordinates $(z,c)$
with group law
\[
      (z,c)(z',c')=(z+z',c+c'+\langle z,z'\rangle)
\]
for the alternating form on the middle plane, and is
elementary abelian in characteristic two. In both cases
$t=1$ or $3$, since every orbit of tame characters
under squaring has length at most two and the kernel
on the graded pieces is unipotent. If $t=3$ then
$D/I$ has even order since Frobenius acts by inversion
on the tame quotient, so $r<v$. Lemma~\ref{comparison:elementary}
applied over the maximal tamely ramified subextension
gives
\[
       \delta\le 3-\frac1{2t}-\frac2{2^r}
       \le \begin{cases}
           5/2-2/2^v & (t=1),\\
           17/6-4/2^v & (t=3).
       \end{cases}
\]
Both bounds imply \eqref{comparison:uniform}.
Indeed $v\ge2$. For $t=1$ the claim is
$(4-3\eta)/2^v\le9/8$, and for $t=3$ it is
$(2-3\eta)/2^v\le19/24$.

It remains to consider a symplectic full flag. The
characters on the graded lines are unramified because
$k^\times$ has odd torsion and the residue field of
$\Q_2$ has size two. Thus $I=P$. If $P$ is elementary
abelian the bound for $t=1$ above still applies. Take
$P$ non-elementary. In the antidiagonal alternating
form the upper unitriangular matrices are
\begin{equation}\label{comparison:matrix}
 U(a,b,c,d)=\begin{pmatrix}
 1&a&c&d\\0&1&b&c+ab\\0&0&1&a\\0&0&0&1
 \end{pmatrix}.
\end{equation}
The pair $(a,b)$ is additive. Its kernel $Z$ in $P$
is central and elementary abelian, and
\[
                   U(a,b,c,d)^2=U(0,0,ab,a^2b).
\]
Apply Lemma~\ref{comparison:central} to the completion of $L$
over its maximal unramified subfield, writing $m$ for
the rank of $C=P/Z$. Recall the integral formula
\[
               \delta=\int_{-1}^{\infty}(1-|P^u|^{-1})\,du .
\]

First suppose Frobenius has trivial diagonal. Then
$D$ is unitriangular, and the pair $(a,b)$ is additive
on $D$ itself. Its image on inertia has rank at most
two, since the elementary abelian quotient of
$\Z_2^\times$ has rank two by local reciprocity. Thus
$m\le2$. Integrating over the intervals ending at
$2,5/2,3$ gives
\[
  \delta\le 3(1-2^{-r})+\tfrac12(1-2^{-2})+\tfrac14
          =\frac{29}{8}-\frac3{2^r}.
\]
This suffices since $D$ is a $2$-group and $r=v$
would force $D=I$. In detail, if $\eta=1$ we use
$3/2^r\ge3/2^v$. If $\eta=0$ then $r<v$, since otherwise $P=I$ would
be a Sylow subgroup containing the $2$-group $D$, and
$3/2^r\ge6/2^v$.

Otherwise let the diagonal be $(x,y,y^{-1},x^{-1})$.
Frobenius acts on $C$ by multiplying $a,b$ by $x/y,y^2$,
at least one of which is nontrivial. The vector
$\omega$ of Lemma~\ref{comparison:central} is fixed by Frobenius,
by equivariance of Kummer theory and valuation. It has
a zero coordinate and hence its lifts have square one.
Here $r\ge3$. Indeed for $r=2$ the non-elementary
group $P$ would be cyclic of order four, and the
image of a generator in $C$ would be fixed and have
both coordinates nonzero. Lemma~\ref{comparison:central} now gives
\[
 \delta\le 3(1-2^{-r})+\tfrac12(1-2^{-\lfloor r/2\rfloor})
          \le\frac{29}{8}-\frac6{2^r},
\]
since $2^{r-3}+2^{\lceil r/2\rceil-1}\ge3$.
Finally $6/2^r\ge(6-3\eta)/2^v$ because $r\le v$. This proves
\eqref{comparison:uniform}.
\end{proof}

\subsection{The odd part of the degree}\label{comparison:degree}

\begin{prop}\label{comparison:odd}
The odd part of $n$ is five.
\end{prop}
\begin{proof}
The term involving $\eta$ in \eqref{comparison:uniform} is
compensated by the primes of norm two in the explicit
formula. This allows a single test function for all
degrees. Put $b=16/3$, $c=\pi/(2b)$ and take
\[
 F(x)=(1-|x|/(2b))\cos(cx)+\pi^{-1}\sin(c|x|)
                       \qquad(|x|\le2b),
\]
extended by zero. This is the normalized autocorrelation of
$\cos(ct)$ on $[-b,b]$ extended by zero, so it is
nonnegative and has nonnegative Fourier transform. Put
\[
 J(s)=\int_0^{2b} F(x)e^{-sx}\,dx
     =\frac{s}{s^2+c^2}+
        \frac{c^2(1+e^{-2bs})}{b(s^2+c^2)^2}.
\]
By OpenAI's theorem \cite[Theorem~1.1]{OAI}, every zero
of $\zeta_L(s)$ in the critical strip has real part $1/2$.
This is the only use of the Riemann hypothesis in the paper.
Thus the zero terms in Poitou's explicit formula have
the required sign. We use \cite[pp.~145--147, (12)
and (14)]{Poi}, retaining the contribution from primes
above two. Writing $s_j=j+1/2$, we obtain
\begin{align*}
 \log\rd(L)&\ge
    \gamma+\log(8\pi)-\sum_{j\ge0}\left(\frac1{s_j}-J(s_j)\right)
       -\frac{2(J(-1/2)+J(1/2))}{n}+U,\\
 U&=\frac{2\eta\log2}{2^v}
               \sum_{j=1}^4\frac{F(j\log2)}{2^{j/2}} .
\end{align*}
Indeed the archimedean contribution independent of
signature in (14) is $\gamma+\log(8\pi)$ minus
\[
  \int_0^\infty\frac{1-F(x)}{2\sinh(x/2)}\,dx
     =\sum_{j\ge0}\left(\frac1{s_j}-J(s_j)\right).
\]
Here the constant is the value for $F=1$, using
$\Gamma'(1/2)/\Gamma(1/2)=-\gamma-2\log2$.
The two pole terms are the transforms of $F$ at zero
and one. We dropped the nonnegative signature term
and, when $\eta=1$, kept the first four powers of each
of the $n/2^v$ primes of norm two in (12).

We record elementary bounds for the constants.
Using $0.0867<c^2<0.087$ and replacing $1+e^{-2bs}$
by $1$ in the lower bound for $J(s)$, the first two
summands are less than $0.374$ and $0.022$. The tail
is bounded by
\[
       c^2\sum_{j\ge2}s_j^{-3}
             \le c^2\int_2^\infty x^{-3}\,dx <0.011
\]
by convexity. Also $\gamma+\log(8\pi)>3.801$ and
\[
     2(J(-1/2)+J(1/2))=
             \frac{4c^2(1+\cosh b)}{b(1/4+c^2)^2}<61
\]
since $\cosh b<104$. On $[0,2b]$ one has
$F(x)\ge\cos(cx)\ge1-c^2x^2/2$, since
$\sin u-u\cos u$ is nonnegative on $[0,\pi]$.
As $c\log2<0.21$ and $2^{-1/2}>0.7$,
\[
  2\sum_{j=1}^4\frac{F(j\log2)}{2^{j/2}}
   \ge 2\sum_{j=1}^4(1-(0.21j)^2/2)\,0.7^j>3 .
\]
Combining with \eqref{comparison:rd} and \eqref{comparison:uniform} gives
\[
 3.394-\frac{61}{n}
   <\log\rd(L)-\frac{3\eta\log2}{2^v}
   \le \frac{29}{8}\log2+\frac45\log3-\frac{6\log2}{2^v}
   <3.392-\frac{6\log2}{2^v}.
\]
Hence $n/2^v<61/(6\log2)<15$. This odd integer is
divisible by five, so it is five.

Numerically,
\[
 \gamma+\log(8\pi)-\sum_{j\ge0}\Bigl(\frac1{s_j}-J(s_j)\Bigr)=3.3990\ldots,
 \qquad 2\bigl(J(-\tfrac12)+J(\tfrac12)\bigr)=59.99\ldots,
\]
and $\tfrac{29}8\log2+\tfrac45\log3=3.39155\ldots$, so the margin is
small. The discriminant bounds which do not assume the Riemann
hypothesis tend to $\log(4\pi e^\gamma)=3.108\ldots$ and do not suffice
here.
\end{proof}
\subsection{The image and the inducing field}

\begin{lem}\label{comparison:lines}
$G$ is the normalizer of a subgroup of order five in $S_5$.
The representation is induced from a character of a
cyclic quartic field unramified outside two and inert at three.
\end{lem}
\begin{proof}
Act on the five cosets of a Sylow $2$-subgroup. The
kernel is a normal $2$-subgroup, hence trivial, since
its fixed space is nonzero and $G$-stable and the action of
$G$ is faithful. Consequently
$n$ divides $120$, and $20\mid n$ and Proposition~\ref{comparison:odd}
give $n=20$ or $40$. The number of Sylow $5$-subgroups
divides eight and is one modulo five, so equals one.
The normalizer of a subgroup of order five has order twenty, proving
the first assertion. The four inertia eigenlines at
three are therefore permuted by $G$ and Frobenius
cycles through them. Their common stabilizer for the
individual lines is $C_5$. Its fixed field $J'$ has
the asserted properties and any one of the line
characters induces $\br$.
\end{proof}

\subsection{The two cyclic quartic fields}

\begin{proof}[Proof of Theorem~\ref{comparison:unique}]
By Kronecker--Weber the order-four character cutting out
$J'$ factors through $(\Z/16\Z)^\times$, since every
element of $1+16\Z_2$ is a fourth power in $\Z_2^\times$.
This group has just two cyclic quotients of order four
up to their kernels. With $\zeta$ a primitive sixteenth
root of unity the two fields are generated by
$\zeta+\zeta^{-1}$ and $\zeta-\zeta^{-1}$, with respective
polynomials
\[
                     X^4-4X^2+2,\qquad X^4+4X^2+2 .
\]
They have the common quadratic subfield $\Q(\sqrt2)$.
Three is inert in both fields since its square modulo
sixteen generates the subgroup of squares of order two.

Each has absolute discriminant $2^{11}$ by the polynomial
discriminant and the Eisenstein criterion at two. Both
have class number one. The Minkowski bound is less
than seven, the dyadic prime is principal by the norm
of the indicated generator, and there are no primes of
norm three or five since these primes are inert in $\Q(\sqrt2)$. The inducing character has order
five, hence is unramified at two since the residue field
is $\F_2$. Its conductor is $(3)$ and there is no sign
condition at infinity.

The ray group is the quotient of $\F_{81}^\times$ by
the image of the units. In the real field let $x$ be
the displayed generator. The unit $x-1$ has sixteenth
power $x^2+2x$ modulo three, which is nontrivial.
Thus the unit image has order divisible by five,
ruling out this field since $80=16\cdot5$.
A computation with PARI confirms this. The ray class group of
modulus $(3)$ is trivial for this field and cyclic of order ten for the
field $J$ below.

It remains to consider $J=\Q(\sqrt{-2-\sqrt2})$, the
second field. It is CM with real subfield $\Q(\sqrt2)$. Every
unit $u$ has $u/\overline u$ a root of unity by Kronecker's
theorem. The field contains no fifth root of unity since
it is unramified at five. Conjugation induces the ninth power
on $\F_{81}$, so $u^{1-9}$ has trivial $5$-part modulo three.
Thus the unit image has trivial $5$-part. There are exactly
four nontrivial characters of odd order of this ray group.
They are permuted transitively by Frobenius at three, so their
inductions agree.

Conversely, induction of any of these characters gives
the required representation. The restriction to $G_J$ is
the sum of its four powers with exponents $1,2,3,4$,
and the cyclic quotient permutes these lines faithfully.
The image thus has order $20$ and is $C_5\rtimes C_4$.
An element inducing the generator of $C_4$ has fourth power
in $C_5$ fixed under the generator and hence trivial.
In a cyclically permuted basis the form pairing opposite
lines with coefficient one is alternating and invariant
in characteristic two. Its isomorphism class is unique by
Schur's lemma and the algebraic closure of $k$.
Finally inertia at two surjects onto $C_4$ and meets $C_5$
trivially. Its normalizer has order four, so it is the entire
decomposition group. A four-cycle in characteristic two has
one Jordan block.
\end{proof}

The representation in Theorem~\ref{comparison:unique} has a model
over $\F_2$ with its alternating pairing. Identify its
image with the affine group on five letters and use the
sum-zero subspace of its permutation module. The dot
product is alternating and nondegenerate there. The
translation subgroup has exactly the four prescribed
characters on this subspace.

\subsection{Proof of the automorphy criterion}

\begin{proof}[Proof of Theorem~\ref{comparison:target}]
Take $Y\in\mathcal Y$ and choose a stable lattice.
The four inertia lines at three are distinct on
reduction and are permuted transitively by Frobenius.
Thus the reduction is absolutely irreducible.
Scale the alternating pairing to be integral and
nonzero modulo the maximal ideal. The reduced form
is perfect by irreducibility and its multiplier is
trivial. Theorem~\ref{comparison:unique} therefore
identifies the reduction with the induction from $J$.
All the hypotheses of Theorem~\ref{lifting:main}
below now hold. This gives automorphy of the polarized
pair over $\Q$ and completes the proof.
\end{proof}

\clearpage
\appendix
\appendicestrue
\addtocontents{toc}{\protect\addvspace{3pt}}

\section{Lifting for the image of order twenty}\label{app:global}

We record the rank-four consequence of the lifting
theorem used in \S\ref{comparison:residual}.
We first recall the statement. Put
$M_n=\operatorname{lcm}(1,\ldots,n)$.

\begin{thm}[{\cite[Theorem~10.1]{ALT}}]\label{lifting:ALT}
Let $K_0$ be a totally real field, $n\ge2$ an even integer, and let
$Y:G_{K_0}\to\GSp_n(\bQ_2)$ have multiplier $\eps_2^{1-n}$. Suppose the
following conditions hold.
\begin{enumerate}
\item $Y$ is finitely ramified, has finite inertia at every odd place,
and is potentially crystalline with $n$ distinct Hodge--Tate weights
for each embedding at the places above two.
\item The reduction of $Y$ is $\Ind_{G_J}^{G_{K_0}}\bar\chi$, where
$J/K_0$ is a Galois CM extension of degree $n$ with soluble Galois group
and cyclic Sylow two-subgroup. The residual image of $G_J$ contains a
matrix $a$ such that $a^{M_n}$ has $n$ distinct eigenvalues.
\item The polarized pair $(Y,\eps_2^{1-n})$ is automorphic over a finite
totally real Galois extension of $K_0$.
\end{enumerate}
Then $(Y,\eps_2^{1-n})$ is automorphic over $K_0$.
\end{thm}

There is no condition on the field of potential automorphy other than
those in \textup{(3)}, and no irreducibility is assumed over it.
Write
$J=\Q(\zeta_{16}-\zeta_{16}^{-1})$. Let
$\bar\chi$ be an order-five ray character of $J$
of conductor $(3)$ and put
$\bar\theta=\Ind_{G_J}^{G_\Q}\bar\chi$.

\begin{thm}\label{lifting:main}
Let $Y:G_\Q\to\GSp_4(\bQ_2)$ have multiplier
$\eps_2^{-3}$ and reduction $\bar\theta$. Suppose
that $Y$ is finitely ramified, has finite inertia at
every odd prime and is potentially crystalline at
two with four distinct Hodge--Tate weights. If
$(Y,\eps_2^{-3})$ is automorphic over a totally real
Galois extension of $\Q$, then it is automorphic
over $\Q$.
\end{thm}
\begin{proof}
Apply \cite[Theorem~10.1]{ALT} with $K_0=\Q$ and
$n=4$. The field $J$ is cyclic CM of degree four.
Since three is inert, Frobenius permutes the four
nontrivial characters of the order-five quotient of
inertia transitively. Thus the four conjugates of
$\bar\chi$ are distinct. A generator of this inertia
quotient belongs to the image of $G_J$ and has
eigenvalues
\[
                        \zeta,\ \zeta^2,\ \zeta^3,\ \zeta^4
\]
for a primitive fifth root of unity in $\bF_2$.
Since $M_4=\operatorname{lcm}(1,2,3,4)=12$ is prime
to five, the twelfth power still has distinct eigenvalues.
This verifies condition \textup{(2)} of
Theorem~\ref{lifting:ALT}: the group of $J/\Q$ is cyclic of order four,
so it is soluble with cyclic Sylow two-subgroup, and the reduction of
$Y$ is $\bar\theta$ by hypothesis. Condition \textup{(1)} is the
hypothesis on the ramification of $Y$, since $\eps_2^{1-n}=\eps_2^{-3}$
and there is a single embedding of $\Q_2$. Condition \textup{(3)} is
the last hypothesis.
\end{proof}

\paragraph{Why a quadratic self-twist is allowed.}
We spell out the possibilities in the reduction to
strong irreducibility of \cite[Lemmas~10.2--10.4]{ALT}.
The identity component of the algebraic monodromy group
acts with multiplicity one, by regularity. Its irreducible
summands are permuted transitively. On reduction in a
lattice adapted to this sum, the element of order five
preserves each summand, since there are at most four.
Its eigenlines therefore partition into blocks, permuted
by the cyclic quartic quotient. There are exactly three
possibilities.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Blocks & Dimension of a block & Field of its stabilizer\\
\midrule
$1$ & $4$ & $\Q$\\
$2$ & $2$ & $\Q(\sqrt2)$\\
$4$ & $1$ & $J$\\
\bottomrule
\end{tabular}
\end{center}
In the middle case the two inverse pairs give the
blocks. Each plane is symplectic and after a Tate
twist has multiplier $\eps_2^{-1}$. Its residual
inducing extension is $J/\Q(\sqrt2)$, and the same
order-five element still has distinct eigenvalues
on the plane. The lifting argument applies in rank
two over this real field. The last case reduces to
algebraic characters. In both cases cyclic automorphic
induction returns to rank four. Thus the lifting
criterion requires no auxiliary local condition
excluding the quadratic self-twist.

\section{The lifting theorems at small odd primes}\label{app:small}

Several results of \cite{BLGGT} are stated for $\ell\ge2(n+1)$ with
irreducible restriction of the residual representation to
$G_{F(\zeta_\ell)}$. In rank four this excludes $\ell=3,5,7$. These
primes occur in \S\S\ref{reduction:types3}--\ref{reduction:last}: three
is the first coefficient prime, and five and seven may belong to the
set $P$. Each statement that we use is available for every odd $\ell$ when
the image of $G_{F(\zeta_\ell)}$ is adequate, as we now explain. Adequacy is supplied by Lemma~\ref{reduction:adequate3} at
three and by Lemma~\ref{reduction:smalladequate} from five on.

In \cite{BLGGT} the bound on $\ell$ enters through
\cite[Proposition~2.1.2]{BLGGT} only. That proposition gives adequacy of
the image of $G_{F(\zeta_\ell)}$, and of its tensor product with an
induced character, in Propositions~3.2.1, 3.3.1 and~4.1.1 there. The
automorphy lifting and finiteness theorems of
\cite[\S\S2.3--2.4]{BLGGT}, which rest on Thorne's theorems, are stated
with adequacy.

\begin{center}
\small
\begin{tabular}{@{}p{.36\textwidth}p{.30\textwidth}p{.26\textwidth}@{}}
\toprule
Statement & Condition on $\ell$ in the source & Used in\\
\midrule
\cite[Theorem~3.1.2]{BLGGT} & odd & Lemma~\ref{reduction:potential}\\
\cite[Theorems~2.3.1, 2.3.2 and 2.4.1]{BLGGT} & odd, $\zeta_\ell\notin F$, adequate
       & through \cite{DG}, \cite{BG}\\
\cite[Lemmas~1.4.3, 2.2.2, 2.2.4, 5.3.1, A.2.1, Theorem~2.1.1]{BLGGT} & none & throughout\\
\cite[Theorem~1]{DG} & odd, $\zeta_\ell\notin F$, adequate
       & Lemma~\ref{reduction:potential}, Proposition~\ref{reduction:global}\\
\cite[Theorem~5.2.1]{BG} & odd, $\ell\nmid n$, $\zeta_\ell\notin F$, adequate
       & Proposition~\ref{reduction:global}\\
\bottomrule
\end{tabular}
\end{center}

Here \cite[Theorem~1]{DG} replaces \cite[Theorem~4.2.1]{BLGGT}, and
\cite[Theorem~5.2.1]{BG} replaces \cite[Theorem~4.3.1]{BLGGT}. The
two remaining statements with the bound, the potential automorphy
theorem \cite[Theorem~4.5.1]{BLGGT} and the compatible systems of
\cite[Theorem~5.5.1]{BLGGT}, are not used as stated. In their place we
use Proposition~\ref{small:pot} below and
Lemma~\ref{reduction:compat}.

\begin{prop}[Potential automorphy]\label{small:pot}
Let $F$ be a totally real field, $n$ an even positive integer and
$\ell$ an odd prime. Let $W:G_F\to\GSp_n(\bQ_\ell)$ be finitely
ramified with multiplier $\eps_\ell^a$, $a$ odd. Suppose that $W$ is
regular and potentially diagonalizable at every place above $\ell$, and
that the image of $G_{F(\zeta_\ell)}$ under the reduction $\overline W$
is adequate. Let $F^{\rm av}/F$ be a finite extension. Then
$(W,\eps_\ell^a)$ is automorphic, of level potentially prime to $\ell$,
over a finite totally real extension $E/F$ which is Galois over $F$
and linearly disjoint from $F^{\rm av}$.
\end{prop}

By \cite[Theorem~1.1]{DF} potential diagonalizability holds as soon as
$W$ is potentially crystalline above $\ell$. For $F=\Q$ and $n=4$ this
is Lemma~\ref{reduction:potential}.

\begin{proof}
The integer $1-n-a$ is even. Twisting by $\eps_\ell^{(1-n-a)/2}$ we may
assume $a=1-n$. The twist does not change the image on
$G_{F(\zeta_\ell)}$, regularity or potential diagonalizability. The
pair is totally odd, since the form is alternating and the multiplier
takes the value $-1$ on complex conjugations.

Let $F_1$ be the Galois closure over $F$ of the compositum of
$F^{\rm av}$, the field cut out by $\overline W$ and $F(\zeta_\ell)$.
Apply \cite[Theorem~3.1.2]{BLGGT} to the single representation
$\overline W$, with $F_0=F$ and avoiding $F_1$. Its hypotheses are that
$\ell$ is odd, $n$ is even and the multiplier is $\bar\eps_\ell^{1-n}$.
We obtain a totally real Galois extension $E/F$ linearly disjoint from
$F_1$, and a regular algebraic cuspidal polarized automorphic
representation $\pi$ over $E$, ordinary of weight zero, whose residual
representation is $\overline W|_{G_E}$.

Choose an imaginary quadratic field $M_0$ in which $\ell$ splits, such
that $M=EM_0$ is linearly disjoint from $EF_1$ over $E$. Then $M$ is a
CM field not containing $\zeta_\ell$, and
\[
       \overline W(G_{M(\zeta_\ell)})=\overline W(G_{F(\zeta_\ell)})
\]
by the two disjointness conditions. In particular $\overline W|_{G_M}$
is irreducible, and so is $W|_{G_M}$. The base change of $\pi$ to $M$
is cuspidal by this residual irreducibility. It is again ordinary, as in
\cite[proof of Proposition~3.3.1]{BLGGT}. Thus the residual pair over
$M$ is ordinarily automorphic.

All hypotheses of \cite[Theorem~1]{DG} now hold for $W|_{G_M}$: the
prime $\ell$ is odd, $W|_{G_M}$ is regular algebraic, irreducible and
polarized, potentially diagonalizable above $\ell$, the image of
$G_{M(\zeta_\ell)}$ is adequate, $\zeta_\ell\notin M$, and the residual
pair is ordinarily automorphic. Hence $W|_{G_M}$ is automorphic of
level potentially prime to $\ell$. Since $M/E$ is quadratic and
$W|_{G_M}$ is irreducible, \cite[Lemma~2.2.2]{BLGGT} gives automorphy
over $E$. Undo the twist.
\end{proof}

The proof does not use \cite[Proposition~3.3.1]{BLGGT}, which is where
the bound enters in the proof of \cite[Theorem~4.5.1]{BLGGT}. That
proposition supplies an ordinary witness of prescribed weight and
level. The hypothesis of \cite[Theorem~1]{DG} asks only for an ordinary
residual witness, of any weight, and this is what
\cite[Theorem~3.1.2]{BLGGT} gives.

\begin{rem}[Prescribed components]\label{small:BG}
We check the hypotheses of \cite[Theorem~5.2.1]{BG} in the proof of
Proposition~\ref{reduction:global}, for odd $\ell$. The rank is four,
so $\ell\nmid n$. The field $F$ does not contain $\zeta_\ell$, and the
image of $G_{F(\zeta_\ell)}$ is the adequate image of
$G_{\Q(\zeta_\ell)}$; in particular it is absolutely irreducible. The
residual pair is odd. The components at the places above $\ell$ are
potentially diagonalizable by \cite[Theorem~1.1]{DF}. For the auxiliary
CM field of that theorem we take $F$ itself: every place above $S$
splits in $F/F^+$, and $W|_{G_{F^+}}$ is a potentially diagonalizably
automorphic lift by Proposition~\ref{small:pot} and soluble base
change. The proof in \cite{BG} obtains an automorphic point on the
given components from \cite[Theorem~A.4.1]{BLGG} and then finiteness
from \cite[Theorem~2.3.2]{BLGGT}. Both are stated with adequacy, and
neither has a lower bound on $\ell$.
\end{rem}

\begin{rem}[Compatible systems]
After the field of potential automorphy has been chosen, the proof of
\cite[Theorem~5.5.1]{BLGGT} uses soluble descent
\cite[Lemma~2.2.2]{BLGGT}, Brauer's theorem, \cite[Lemma~5.3.1]{BLGGT}
and \cite[Theorem~2.1.1]{BLGGT}. None of these has a condition on
$\ell$. This is the argument of Lemma~\ref{reduction:compat}, where the
irreducibility over the field of potential automorphy is a hypothesis.
In our applications it follows from residual irreducibility and the
disjointness in Proposition~\ref{small:pot}.
\end{rem}

\begin{rem}[Rank two]
For $n=2$ Proposition~\ref{small:pot} applies to every odd $\ell$ for
which the image of $G_{F(\zeta_\ell)}$ is adequate. For $\ell\ge7$
this holds whenever that image is irreducible. For $\ell=3$ and
$\ell=5$ the exceptions are those of \cite[Proposition~A.2.1]{BLGG}.
In the present paper rank-two representations in characteristics three
and five are lifted only through \cite[Propositions~2.7 and~A.2]{DDFP},
where these exceptions are treated. The other rank-two congruences are
in characteristics $N$, two and $h\ge13$.
\end{rem}

\Needspace{12\baselineskip}
\section*{AI disclosure}
\markboth{AI disclosure}{AI disclosure}
During the preparation of this article, the authors used ChatGPT
(OpenAI) as an assistant in mathematical research and manuscript
preparation. Its use included exploring proof strategies, checking
mathematical arguments, investigating possible simplifications,
assisting with computations and verification scripts, checking
references, and drafting and revising portions of the exposition.
AI-generated suggestions and calculations were critically examined
and revised where necessary. The authors take full responsibility
for the mathematical content, proofs, computations, and conclusions
of the article.

\clearpage
\phantomsection

\end{document}